\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[paper=a4paper,textwidth=155mm,textheight=231mm,centering]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{26,65,112}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Finite Reconstruction and Sharp Arity Bounds for Excursion Operators},pdfauthor={},pdfsubject={Integral Spectral Geometry, Paper 2}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Reg}{Reg}

\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Ga}{\mathbf G_a}

\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}

\newcommand{\fd}{\mathfrak d}
\newcommand{\fz}{\mathfrak z}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fm}{\mathfrak m}
\newcommand{\ft}{\mathfrak t}
\newcommand{\bgamma}{\boldsymbol\gamma}
\newcommand{\bdelta}{\boldsymbol\delta}
\newcommand{\bone}{\mathbf 1}
\newcommand{\ssm}{\mathrm{ss}}

\title[Integral Spectral Geometry II \enspace$\cdot$\enspace Reconstruction and sharp arity bounds]
{Finite Reconstruction and\\
Sharp Arity Bounds for Excursion Operators}
\author{}
\date{}

\newcommand{\contentsgroup}[1]{%
  \addtocontents{toc}{\protect\par\protect\addvspace{.55em}%
    \protect\noindent\protect\textit{#1}\protect\par\protect\nobreak}}

\begin{document}

\begin{abstract}
For a split connected reductive group over a function field,
we recover every excursion operator on cuspidal functions from
the arithmetic action on one moving shtuka cohomology space and
the maps on its full diagonal. The coefficient depends only on
the dual group.

At hyperspecial level in genus \(g\ge1\), one tuple of at most
\(2g+1\) based Frobenius elements generates the integral excursion
order at every depth for a fixed coefficient prime. This bound
is sharp even for separating two labels. For every \(g\) there
are distinct cuspidal labels that agree on every tuple of \(2g\)
arguments. For pairs remaining distinct over all constant-field
extensions the sharp bound is \(2g\).

In characteristic zero the infinitesimal part of the action
factors through arithmetic degree. Setting the degree variables
to zero recovers the semisimple part of each operator. For even
special orthogonal groups the maximal separating arity grows
logarithmically in the rank. We construct pairs of prescribed
arity and compute their exact congruence ideals, including at
the prime two.
\end{abstract}
\maketitle

\begin{quotation}
\small\noindent
AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.
\end{quotation}

\section{Introduction}

Two cuspidal lines for split \(\SO_8\) can have identical
Hecke eigenvalues at every place yet be distinguished by one
invariant of two arguments. How much data determines the whole
excursion action? How much can a single pair require?

For a split connected reductive group with dual \(D\), an excursion
of arity \(r\) reads a simultaneous conjugation invariant on
\(D^r\) at \((\sigma(\gamma_i))_{i=1}^r\) on a label \(\sigma\).
The two-sided convention adds a common identity leg. The arguments
range over the arithmetic fundamental group of the good open.
A based Frobenius specifies a good place and a path to the base point.
\[
\begin{array}{lll}
 \text{Fixed data}&\text{Task}&\text{Sufficient data}\\ \hline
 D&\text{recover the action}&\text{one coefficient and diagonal maps}\\
 \text{curve, level, }\ell&\text{generate the order}&
     \text{one based Frobenius tuple}\\
 \text{genus }g\ge1&\text{separate labels}&
     2g+1\text{ arguments, or }2g\text{ for persistent pairs}
\end{array}
\]
The bounds in the last row are sharp at hyperspecial level. Persistent pairs
remain distinct over every constant-field extension.

\subsection{Reconstruction at fixed group}
Use the cuspidal functor of V.~Lafforgue and integral operations
of Xue as in Sections~\ref{sec:input} and~\ref{sec:order}.
Write \(C\) for the empty-leg space, called the unit, and
\(\cB\subset\End(C)\) for its excursion algebra.

\begin{theorem}[Finite reconstruction]\label{thm:recon}
One nonempty finite set \(I\) and one coefficient \(W\) for \(D^I\),
chosen from \(D\) alone, have the following property at every
allowed level. From the action of the separate arithmetic arguments
on \(M=H_{I,W}\) and endomorphisms on the full diagonal one recovers
the unit, the matrices of all excursions and their products, and all
joint generalized spaces. One coordinate of the moving action gives
a finite list of candidate parameters containing every occurring
one. One common finite matrix span gives their ranks, including
zeros, also on ordinary multiplicity spaces.
\end{theorem}

The uniform choice is the coefficient. To compute the common
span in Section~\ref{sec:list} one uses the moving monodromy,
for instance generators of a Zariski-dense subgroup. Knowing
only the isomorphism class of the moving representation would
discard the relative positions of the diagonal maps.

\subsection{One tuple at every coefficient depth}
For a fixed coefficient prime \(\ell\) different from the curve
characteristic, let \(\OO\) be the ring of integers of a sufficiently
large finite extension of \(\Q_\ell\). Under the integral hypotheses
of Section~\ref{sec:order} there is one tuple \(\bdelta\) of
based Frobenius elements at distinct good places such that
\[
  \cB_{\OO}
   =\{\Theta_f(\bdelta): f\in\OO[D^a]^D\},\qquad a=|\bdelta|.
\]
Here \(\cB_{\OO}\) is the order of operators on integral cuspidal
functions. Theorem~\ref{thm:order} also tests substitution in
any slot by adjoining just one variable. At hyperspecial level
one can take \(a\le2g+1\). The construction uses a finite quotient
of the compact moving image after its congruence dimensions
stabilize. Equality at two successive depths alone does not
certify stabilization.

The order on the lattice, its image on eigencharacters and the
lattice itself carry different information. For example, fix the
diagonal order with difference ideal \(\varpi^{h_0}\OO\), where
\(\varpi\) is a uniformizer, and the involution swapping the
two axes. The sum of the intersections of a stable lattice with
the axes can have any colength from zero through \(h_0\) in
that lattice (Section~\ref{sec:lattices}).

\subsection{What the characters forget}
The preceding reconstruction keeps the operators on generalized
spaces. Their characters see only the reduced quotient. We show
that a single additive direction accounts for the difference.

Let \(U\) be the unramified open curve, \(\Pi=\pi_1(U)\), and let
\(\deg:\Pi\to\Z_\ell\) send geometric Frobenius on the constants
to one. Over \(k=\overline{\Q}_\ell\) put \(h=|\Phi_D^+|\).
The algebraic monodromy of the finite moving action in Lemma~\ref{lem:rho} has
a reductive quotient \(P\). Write \(\bar\gamma\) for the projected
argument.

\begin{theorem}[Degree direction]\label{thm:degree}
For \(f\in k[D^a]^D\) the actual excursion matrix has the form
\[
  \Theta_f(\bgamma)
   =\Psi_f\big((\bar\gamma_i,\deg\gamma_i)_{i=1}^a\big)
\]
for a regular \(\cB\)-valued function on \((P\times\Ga)^a\)
of total additive degree at most \(h\). Setting all additive
coordinates to zero gives the semisimple part of that matrix.
In particular tuples of geometric arguments, including mixed
tuples of wild inertia elements, act semisimply. One has
\[
       (\rad\cB)^{h+1}=0,\qquad
       \dim_k\cB_\sigma\le |W_D|
\]
for each local factor \(\cB_\sigma\).
\end{theorem}

At any finite level the group-wide bound admits a refinement
after fixing ordinary Hecke eigenvalues. Take the positive
part of one good Satake class by taking absolute values
on torus characters, and let \(h_v\) count the positive
roots of its centralizer. On the whole eigenspace the
excursion radical has zero \((h_v+1)\)-st power. A strongly
regular class suffices for reducedness even when \(h_v=h\)
(Theorem~\ref{thm:satake}). Corollary~\ref{cor:minimal}
gives another reducedness test using the adjoint fixed space
of Paper I \cite[Proposition~17.1]{I}.

At hyperspecial level Paper I
\cite[Theorem~1.2, Proposition~3.2 and Corollary~8.6]{I}
gives reducedness for split reductive groups under its hypotheses,
by decomposing the lattice quotient into central characters.
For split \(G_2\) at arbitrary finite level,
Theorem~\ref{thm:g2finite} proves semisimplicity by the
seven-dimensional trace alone. The extension from the unit
to a filtration on all moving tests is treated separately in
Appendix~\ref{sec:movingappendix} under the character hypothesis
there.

\subsection{Sharpness for pairs}
We now vary the group. In the first construction one involution
acts by inversion on the translations in all character planes.
This is the common inversion hypothesis in the minimality assertion.

\begin{theorem}[Sharp separation]\label{thm:sharp}
For \(r\ge2\) take \(L=2^r\). Alternatively, for any odd prime
\(p\), take \(L\) to be the least even integer at least
\((p^r-1)/(p-1)\). On a smooth projective
curve over a finite field there is an everywhere hyperspecial
ordinary cuspidal type for split \(\SO_{2L}\) of multiplicity
exactly two. Its simultaneous eigenlines have the following properties.
\begin{enumerate}
\item Every invariant function on every tuple of fewer than
\(r\) arguments gives equal values.
\item A single Pfaffian excursion on \(r\) geometric arguments
has nonzero opposite values. Together with pullback by an outer
involution it generates the full matrix algebra of the pair.
\item These statements hold for the same tuple and function after
every finite extension of the constant field.
\end{enumerate}
Both plane counts are minimal among generalized dihedral
constructions by irreducible character planes, in the second
case with elementary abelian translations of exponent \(p\).
\end{theorem}

On each of \(L\) orthogonal planes translations act by inverse
characters. Every shorter tuple admits a common orientation
reversal on some plane. At arity \(r\) the skew parts of the
translations span an invertible operator, giving the Pfaffian.
Corollary~\ref{cor:jointtower} combines this with Paper I
\cite[Theorem~1.3]{I} to prescribe survival and separating
arity independently on a product group.

Allowing different reflections on the planes reduces the
dimension. Theorem~\ref{thm:logrank} gives arity \(r\ge3\)
in \(\SO_{2^r+2}\) and proves that the largest separating
arity for \(\SO_{2L}\) grows logarithmically in \(L\), even
allowing infinite images. Its upper bound comes from halving
the space of extra self-adjoint commuting operators.

Paper I supplies occurrence for the examples.
The reconstruction and degree arguments are independent of it.
Put \(\delta=2\) for the first construction and
\(\delta=\zeta_p-1\) for the second.
The image of the integral excursion order under the two
eigencharacters is
\begin{equation}\label{eq:intropair}
       \boxed{\quad\{(u,v)\in\OO^2:u-v\in\delta^L\OO\}.\quad}
\end{equation}
An integral correction of the Pfaffian attains this ideal.
The first separating depth is \(1+L v_\varpi(\delta)\),
where \(\varpi\) is a uniformizer.
At every precision where they separate, the exact arity is \(r\).
We prove these assertions in Section~\ref{sec:sharp}.

At fixed genus \(g\ge1\) there are two sharp bounds.
Theorem~\ref{thm:allgenus} gives maximum arity \(2g+1\) and
maximum \(2g\) for labels distinct throughout the constant-field
tower. A central quotient of a product of rank-one groups
attains the first maximum even in genus one. For \(g\ge2\)
Theorem~\ref{thm:genusarity} attains it within split even
orthogonal groups.

For the genus-one \(\SL_n\) type of Paper I a fixed pair
already generates the integral order. Theorem~\ref{thm:commorder}
computes it at all coefficient primes and
Corollary~\ref{cor:commdepth} determines when two labels first
separate.

\clearpage
\tableofcontents

\contentsgroup{Reconstruction over a field and over its ring of integers}

\section{Moving cohomology and excursion identities}\label{sec:input}

Let \(X/\F_q\) be a smooth projective geometrically connected curve,
\(N\) a finite level subscheme, \(U=X\setminus |N|\), and
\(G/\F_q\) split connected reductive. Choose the discrete central
lattice \(\Xi\) of the shtuka construction, so that the central
degree quotient is compact. We fix a geometric generic point and
compatible paths, a prime \(\ell\nmid q\), a square root of \(q\)
and a split dual group \(D=\widehat G\) over \(k\). All finite
collections of coefficient data used for continuity are defined
over finite extensions of \(\Q_\ell\).

\subsection{Geometric input}
For each finite set \(I\) and algebraic representation \(W\) of
\(D^I\), use the finite-dimensional degree-zero cuspidal moving
space \(H_{I,W}\). We use the following features of
\cite[Proposition~7.4]{VLsurvey} and \cite[\S\S10--12]{VL}.
\begin{enumerate}
\item The spaces are additive and functorial in \(W\), with
continuous commuting arithmetic actions in the separate legs.
The action on the good open factors through \(\Pi^I\).
\item A map \(I\to J\) gives the coalescence isomorphism with
\(H_{J,W|_{D^J}}\), restricting along the corresponding diagonal.
It intertwines the argument diagonal, is compatible with composition,
and commutes with the ordinary Hecke action. An unused leg has
trivial argument action.
\item The empty-leg space \(C\) is the space of cuspidal functions
at level \(N\) modulo \(\Xi\), in the bundle convention. Creation
and annihilation by diagonal invariants realize the excursion
relations. Characters of their commutative image on \(C\) are
evaluations at continuous semisimple parameters
\(\Pi\to D(k)\), unique up to simultaneous \(D\)-conjugacy.
At good Frobenius elements the single-argument characters are the
normalized spherical Hecke operators.
\end{enumerate}
Here semisimplicity of a parameter means reductivity of its
Zariski closure, allowing components. The description uses the
Hecke-finite realization and its cuspidal comparison
\cite[Proposition~6.3.3]{Xue}. For specialization and the good-open
action see also \cite[Theorem~4.2.3, Proposition~5.0.4 and
\S7]{XueSmooth}. We will separately state the integral input.
The purely algebraic arguments apply to any system with the
listed properties. Where a character decomposition on additional
moving tests is used, it is specified explicitly.

\subsection{Based arguments}
Put \(I=\{0,1,\ldots,a\}\). For \(f\in k[D^a]^D\) form
\[
        \widetilde f((g_i))=f(g_1g_0^{-1},\ldots,g_ag_0^{-1}).
\]
This is invariant on both sides under the diagonal \(D\).
It is a matrix coefficient \(\xi W((g_i))x\) with both \(x\)
and \(\xi\) diagonal invariant. Indeed use the finite-dimensional
span of right translates of \(\widetilde f\), with vector the
function and covector evaluation at the identity. Finiteness
follows from the coproduct formula. Write \(c_x:C\to H_{I,W}\)
and \(a_\xi:H_{I,W}\to C\) for the maps obtained by coalescing
to one leg and using \(x,\xi\). For the moving action \(R_W\),
\[
          \Theta_f(\bgamma)
             =a_\xi R_W(1,\gamma_1,\ldots,\gamma_a)c_x .
\]
This expression is independent of the coefficient realization.
For fixed arguments it is an algebra map in \(f\). The images
commute across all tuples. For words \(w_1,\ldots,w_a\) in
\(b\) letters and their inverses,
\begin{equation}\label{eq:words}
 \Theta_f(w_1(\bdelta),\ldots,w_a(\bdelta))
              =\Theta_{w^* f}(\bdelta).
\end{equation}
These are operator identities, by the excursion relations
\cite[Definition--Proposition~11.3]{VL}. In detail, tensoring
and fusing gives multiplication, maps of leg sets give repeated
or omitted arguments, and the triple relation gives
\(g g'^{-1}g''\). Setting unused factors equal to the identity
gives products and inversion. Iteration gives \eqref{eq:words}.
The regular coefficient in Section~\ref{sec:reg} also gives a
direct matrix proof of these identities.

\section{Reconstruction from one moving coefficient}\label{sec:moving}

\subsection{Uniform number of slots}
Fix a closed faithful representation \(i:D\hookrightarrow\GL(V)\)
with \(d=\dim V\). Use the closed graph
\[
  g\longmapsto(i(g),i(g)^{-1})\in
E=\End(V)\oplus\End(V),\qquad b_0=2d^2 .
\]
Here \(D\) acts by conjugation. Choose a homogeneous generating
list for \(k[E^{b_0}]^D\), and let \(b\ge1\) bound its degrees.
Such a list exists: the ideal generated in the polynomial ring
by positive-degree invariants has a finite homogeneous generating
sublist of invariants. Averaging coefficients of relations by
the Reynolds operator and inducting on degree gives generation
as an algebra.

\begin{lemma}[From polarization to slots]\label{lem:slots}
For every \(a\), the algebra \(k[D^a]^D\) is generated by
reindexings of functions in \(k[D^b]^D\), allowing identity
entries in unused slots.
\end{lemma}

\begin{proof}
In degree \(n\), the Schur decomposition for the polynomial
functions on \(E^a\), with the slot space identified with \(k^a\),
gives invariant space
\[
        \bigoplus_{\lambda\vdash n}
             \mathbb S_\lambda(E^\vee)^D\otimes
                                      \mathbb S_\lambda(k^a).
\]
All partitions have length at most \(b_0\). For \(a\ge b_0\)
irreducibility on the slot factor shows that the translates
of its copy in the first \(b_0\) coordinates span it. Thus the
invariants are spanned by linear substitutions in products of
the chosen generators. When \(a<b_0\) simply specialize the
unused slots to zero.

A linear substitution may use every slot. Decompose each
substituted \emph{generator} into multihomogeneous parts. Each
part is invariant, and total degree at most \(b\) permits at most
\(b\) nonzero slot degrees. Taking products now proves the
assertion for the polynomial ring. Restriction to the closed
graph in each slot is surjective on invariants by linear
reductivity. No linear combination of group elements has to
be a group element.
\end{proof}

\subsection{Reconstruction on the full diagonal}
Choose algebra generators \(f_j\), \(1\le j\le u\), for
\(k[D^b]^D\), including \(\tr i(g_1)\), and realizations
\((W_j,x_j,\xi_j)\) as above. On the common set \(I=\{0,\ldots,b\}\)
add a coefficient \(W_0=A\boxtimes A^\vee\) on slots zero and
one, where \(A\) is any nonzero finite-dimensional
\(D\)-module. Take \(x_0=\id_A\), \(\xi_0=\tr/\dim A\), with the other
legs unused. Put
\[
        W=\bigoplus_{j=0}^u W_j,\qquad
        M=H_{I,W},\qquad R:\Pi^I\longrightarrow\GL(M).
\]
Extend the pairs by the direct sum maps. For a diagonal
\(D\)-endomorphism \(T\) of \(W\) let \([T]\) denote its action
on \(M\) after full coalescence, transported back. Define
\[
        P_0=[x_0\xi_0],\qquad U_j=[x_j\xi_0],\qquad
                      V_j=[x_0\xi_j].
\]

\begin{proposition}[Diagonal retraction]\label{prop:corner}
\(P_0\) is an idempotent and its image identifies with \(C\).
On that image the matrices
\begin{equation}\label{eq:corner}
  T_j(\bgamma)=
     V_j R(1,\gamma_1,\ldots,\gamma_b) U_j|_{P_0M}
\end{equation}
generate the entire excursion algebra, with its given action.
\end{proposition}

\begin{proof}
Abbreviate creation and annihilation by \(c_j,a_j\).
Functoriality gives
\[
     a_0c_0=1,\quad P_0=c_0a_0,\quad
          U_j=c_j a_0,\quad V_j=c_0 a_j .
\]

Thus \(c_0\) gives the identification with inverse \(a_0\),
and \eqref{eq:corner} is the conjugate of \(\Theta_{f_j}\).
Apply Lemma~\ref{lem:slots} and the algebra identity at fixed
arguments. Intermediate products use \(U_iV_j=[x_i\xi_j]\),
so the ordered composition takes place on the same space.
A second choice of extra pair gives the comparison
\([x_0'\xi_0]\) after common enlargement, with inverse
\([x_0\xi_0']\) on the images. These comparisons compose exactly.
\end{proof}

The input matrices in \eqref{eq:corner} are entirely on \(M\).
The endomorphisms on the full diagonal need not commute with the
separate arithmetic arguments. This is why the construction
specifies the maps as well as the moving representation.

\section{Candidate parameters and generalized multiplicities}\label{sec:list}

\subsection{One coordinate}
Let \(M_1\) denote \(M\) with only slot one acting. If the
unit vanishes all ranks are zero. Otherwise the following
procedure first produces a finite list.

\begin{lemma}\label{lem:constituents}
For every occurring parameter \(\sigma\), each simple constituent
of \(i\sigma\) is a composition factor of \(M_1\).
\end{lemma}

\begin{proof}
For the corresponding character of \(\cB\), evaluation of the
test \(\tr i(g_1)\) in \eqref{eq:corner} makes
\(\tr(i\sigma(\gamma))\) a linear functional of the matrix
on \(M_1\). Extend linearly to \(k[\Pi]\). In the finite image
algebra on \(M_1\oplus i\sigma\), suppose a simple of \(i\sigma\)
were missing from \(M_1\). Lift the corresponding central factor
idempotent of the semisimple quotient to the image algebra.
It acts nilpotently on \(M_1\), by the composition series, and
as a nonzero projection on \(i\sigma\), which is semisimple.
A high power therefore has zero matrix on \(M_1\) and positive
integer trace on \(i\sigma\), a contradiction in characteristic
zero.
\end{proof}

List all sums of these simple types of total dimension \(d\).
Repetitions need not be bounded by their multiplicities on
\(M_1\). For a candidate linear representation \(S\) let
\(K\subset\GL(V)\) be its reductive Zariski closure and take
the connected components of
\begin{equation}\label{eq:reductions}
                         (\GL(V)/i(D))^K .
\end{equation}
Each component gives one \(D\)-conjugacy class of reductions.
Indeed a fixed coset \(g i(D)\) means \(g^{-1}K g\subset i(D)\).
Two such reductions are conjugate precisely on the same orbit
of \(Z_{\GL(V)}(K)\). This group is a connected product of
general linear groups. At the coset the map from its Lie algebra
onto the fixed tangent space is surjective by exactness of
\(K\)-invariants in the tangent quotient. The smooth orbit
therefore attains the tangent dimension and is open in the fixed
locus. The orbits are open and closed, connected and finite in
number by finite type. This proves the assertion. The resulting
systems are continuous by construction.

\subsection{One matrix span for all candidates}
Lift the \(f_j\) to polynomials of degree at most \(m\) in the
graph coordinates. Form
\[
  L_1=M_1\oplus M_1^\vee\oplus k,\qquad
  B_m=\bigoplus_{n=0}^m L_1^{\otimes n},\qquad
  Z_m=M|_{\Pi^b}\oplus B_m^{\boxtimes b}.
\]
The restriction uses identity at slot zero. Choose tuples
\(\bgamma_t\) whose matrices on \(Z_m\) are a basis of the
linear span of the image. At most \((\dim Z_m)^2\) are needed.
Given generators of a Zariski-dense subgroup of that image
closure, one may start with the identity and adjoin right
products by the generators and their inverses until the span
stabilizes. Stability then implies equality with the required
span. This is a finite linear calculation given the monodromy.

For a listed parameter let
\(s_{jt}(\sigma)=f_j(\sigma(\bgamma_t))\). Both the matrix
\(T_j(\bgamma)\) and the scalar \(f_j(\sigma(\bgamma))\) are
linear functions of the matrix of \(\bgamma\) on \(Z_m\).
For the second assertion, each matrix entry of a composition
factor is read by lifting its input to a submodule and extending
the output functional. Duals give inverse entries and tensor
powers give products. The same linear relations therefore hold
on the two sides, for all reductions in \eqref{eq:reductions}.

\begin{proposition}[Rank formula]\label{prop:rank}
For \(n=\dim C>0\) set
\[
  D_\sigma:C\longrightarrow\bigoplus_{j,t} C,\qquad
    z\longmapsto
     \big((T_j(\bgamma_t)-s_{jt}(\sigma)\id)^n z\big)_{j,t}.
\]
The generalized space is \(\ker D_\sigma\), of dimension
\(n-\rk D_\sigma\). Their sum over the list is direct and equals
\(C\). For a split semisimple ordinary algebra commuting with the
operations, restriction to the image of a minimal idempotent
computes the same ranks on its multiplicity space.
\end{proposition}

\begin{proof}
On a joint primary summand each difference is either nilpotent
of index at most \(n\) or invertible. Equality on the selected
values gives equality on all tuples by the common span, then
on all invariants by Lemma~\ref{lem:slots}. Semisimple
parameters with these equalities are conjugate. To see this,
choose finitely many arguments whose images span the algebra
on the sum of the two faithful representations. On each side
the tuple generates a subgroup acting completely reducibly:
its stable subspaces are stable under the entire image algebra.
Such tuples have closed \(D\)-orbits. Indeed a cocharacter limit
places the subgroup in the corresponding parabolic, and a
reductive subgroup of it is conjugate into its Levi by the
unipotent radical. This last assertion follows by eliminating
the cocycle in successive vector quotients using linear
reductivity. The limit is thus conjugate to the tuple, which
is the closed-orbit criterion. Invariants separate closed
orbits. Conjugation of the spanning tuples extends by linearity
to every argument. Lemma~\ref{lem:constituents} supplies every
occurring character, proving exhaustion. The same argument
applies on the image of the ordinary idempotent.
\end{proof}

Concatenating bases of the nonzero kernels gives the projectors
onto the entire generalized blocks by change of basis. In the
cuspidal application the ordinary Hecke image is semisimple:
over complex coefficients it is closed under the Hilbert
adjoint, and one may then take a split scalar extension.
This proves Theorem~\ref{thm:recon}.

\section{Integral reconstruction at one tuple}\label{sec:order}

Let \(\OO\) be the ring of integers of a finite extension of
\(\Q_\ell\), with fraction field \(K\), uniformizer \(\varpi\)
and a split reductive model of \(D\) over \(\OO\).
Write
\[
          B_a=\OO[D^a]^D,\qquad
          \cB_{\OO}\subset\End_{\OO}(C_{\OO})
\]
for the invariant ring and the order generated by all integral
excursions. Use a finite free integral unit and the action of
integral invariant vectors and covectors on finite free labels,
compatible after inversion with the characteristic-zero system.
Assume the combined image of the arguments on the separate
coordinates of the space \(M\) of Proposition~\ref{prop:corner}
has compact closure over a finite coefficient extension. Write
\(\Gamma\) for the actual argument group in this integral setting.
For curves it suffices to use Weil arguments.

\subsection{Geometric meaning of the integral hypotheses}
In the split curve construction use the integral cuspidal
functions with the same level and central quotient as in
Section~\ref{sec:input}. The no-leg unit is torsion-free.
Finiteness of the integral cuspidal kernel is
\cite[Theorem~3.2.1]{Xue}. Specialization and product Weil
transport are given by \cite[Propositions~8.1.2 and 8.2.6]{Xue}
on the generic cohomology. Construction~8.3.3 there uses
integral invariant pairs. Lemma~8.3.5 gives comparison after
inverting the coefficient prime, and Proposition~8.4.2 gives
compatibility with the constant terms, hence preservation of
their joint kernel. Compactness in our argument is required
only on the finite rational moving spaces, where the profinite
action supplies it. We do not assume that invariants formed
after reduction lift integrally.

\begin{theorem}[Integral order and all-slot congruences]\label{thm:order}
There is a tuple \(\bdelta=(\delta_1,\ldots,\delta_a)\) of
actual arguments, chosen from the rational moving monodromy,
such that
\begin{equation}\label{eq:integral}
                   \cB_{\OO}=\Theta(B_a;\bdelta)
                    \quad\text{inside }\End_{\OO}(C_{\OO}).
\end{equation}
Choose algebra generators \(b_i\) of \(B_{a+1}\) and put
\(F_i(g)=\Theta_{b_i}(\bdelta,g)\).
For every \(m\ge1\) the following conditions are equivalent.
\begin{enumerate}
\item All \(F_i(g)\) and \(F_i(h)\) agree modulo \(\varpi^m\).
\item Substituting \(g\) for \(h\) in any slot of any integral
excursion, with arbitrary other arguments, preserves its matrix
modulo \(\varpi^m\).
\end{enumerate}
The equivalence classes form a finite group quotient. On the curve
one can choose \(\bdelta\) to consist of based Frobenius elements
at distinct good places avoiding an arbitrary finite set. One
can take \(a=d_{\rm top}(Q)\), the minimum number of topological
generators of the compact moving image defined below, allowing
the empty tuple for a trivial image. At everywhere hyperspecial
level \(a\le2g+1\). This last bound is sharp for generation of
the order over varying groups and curves of genus \(g\ge1\).
\end{theorem}

\subsection{Integral coefficients and word maps}
Every \(f\in B_a\) admits an integral coefficient realization.
For its two-sided version \(\widetilde f\), let \(W_K\) be the
finite-dimensional span of right translates on the generic
fibre. Put \(A=\OO[D^{a+1}]\) and take \(W=W_K\cap A\).
Integral points are Zariski dense by the big cell over an
infinite DVR. Finitely many such evaluations inject \(W_K\)
into a finite-dimensional coordinate space and embed \(W\) in
a finite free \(\OO\)-module. Thus \(W\) is finite free, of full
rank by clearing denominators. It is stable under the coaction:
write \(W\) as the kernel of \(A\to A_K/W_K\) and tensor by
the flat module \(A\). The coproduct lands in that kernel after
tensoring. Now \(\widetilde f\) and evaluation at the identity
give the desired pair. Conversely restricting a two-sided
invariant coefficient at the first entry \(1\) gives an element
of \(B_a\).

The product and word identities therefore hold on the integral
unit, by \eqref{eq:words} after inversion and torsion-freeness.
The rings \(B_a\) are finitely generated over \(\OO\) by power
reductivity \cite[Theorems~8 and 17]{vdK}. We will apply this
at the arities \(a\) and \(a+1\) once the tuple has been chosen.

\subsection{Compact image and actual Frobenius elements}
Let \(Q\) be the compact closure of the combined image of
\(\Gamma\) in the product of the coordinate representations on
\(M\). By Proposition~\ref{prop:corner} and Lemma~\ref{lem:slots}
each rational excursion on \(b'\) arguments extends continuously
to \(Q^{b'}\). Each integral test has values in the closed
lattice of integral endomorphisms on the dense image, hence on
all of \(Q^{b'}\).

We give the finite-generation argument including \(\ell=2\).
A compact matrix group preserves a lattice: the sum of translates
of any one lattice is bounded and finitely generated. Restrict
scalars to put \(Q\subset\GL_t(\Z_\ell)\), and let
\[
      Q_j=Q\cap(1+\ell^j M_t(\Z_\ell)).
\]
Leading digits embed \(Q_j/Q_{j+1}\) as a subspace of
\(M_t(\F_\ell)\). For \(j\ge2\) raising to the \(\ell\)-th
power carries a digit to the same digit at the next level by
binomial expansion. Hence the subspaces increase and eventually
stabilize. Choose \(s\ge2\) after stabilization. It is eventual
constancy that is needed here, since an early equality alone
would not rule out a later increase.

In fact a closed subgroup \(H\subset Q\) surjecting onto
\(Q/Q_{s+1}\) equals \(Q\). Indeed
\[
  Q_s=(H Q_{s+1})\cap Q_s=(H\cap Q_s)Q_{s+1}.
\]
Thus \(H\cap Q_s\) supplies a basis of the stabilized digit
space. Successive \(\ell\)-powers supply every later digit,
so approximation and closedness give \(Q_s\subset H\).
Consequently
\[
                  d_{\rm top}(Q)=d(Q/Q_{s+1}).
\]
Choose a shortest generating tuple of the finite quotient and
lift it in the dense image. Minimality here concerns generation
of \(Q\). A particular operator image may need fewer arguments.
The stabilization depth itself need not be bounded by matrix
size: the compact group \(1+\ell^m\Z_\ell\) has its first
nonzero digit at arbitrary \(m\ge2\).

In the curve case all requirements are conditions in the one
finite quotient \(Q/Q_{s+1}\). Chebotarev gives arbitrarily many
good places for each required conjugacy class. Changing a path
to the base point realizes the desired element of that finite
quotient. Equivalently one can choose a prime above the given
place. The desired conjugation can be made in the dense Weil
image because the quotient is finite. Thus the places can be
distinct and avoid any prescribed finite set. The choices fix
their relative positions. Ordinary unbased Hecke eigenvalues
alone supply no such choices.

When \(U=X\), \(Q\) is a continuous quotient of the arithmetic
fundamental group, so \(2g\) geometric generators and one
degree-one lift suffice by specialization \cite[Expos\'e~X]{SGA1}.
Theorem~\ref{thm:allgenus} supplies a pair on which every
smaller arity gives equal characters. Such tests cannot generate
the integral order, since even after scalar extension their
values remain equal, while all invariant tests over the fraction
field can be cleared of denominators. This proves sharpness.
The choices of places can depend on the coefficient prime.
For any finite list of primes one may use the same \(2g+1\)
places, by applying Chebotarev to the joint finite image in
the product of the digit quotients. The projections of the
resulting tuple generate each compact image separately.

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Approximate any tuple in \(Q\) by tuples of words in \(\bdelta\).
Equation~\eqref{eq:words} places each approximating value in
\(\Theta(B_a;\bdelta)\), since product and inverse are regular
over \(\OO\). The image is a submodule of a finite free module
over a complete DVR, hence closed. This proves \eqref{eq:integral},
including its index in the saturation.

Congruence for the \(F_i\) implies congruence for every element
of \(B_{a+1}\) by polynomial evaluation. When all other arguments
are words, pull back the test by those words, leaving the
distinguished argument as the last variable. Approximation
and closedness of the congruence relation give the assertion
for arbitrary other arguments. The converse follows by using the
\(F_i\) themselves. Changing several slots in succession preserves
the same precision.

By word substitution the relation is preserved under \(g\mapsto
s g t\) for fixed \(s,t\) and under inversion. Its classes are
therefore cosets of a normal subgroup. The subgroup has finite
index by finiteness of the matrix targets. It is the largest
subgroup invisible in every slot to this precision, proving
the last assertion on congruences.
\end{proof}

The tests extend to \(Q\) and define nested finite continuous
quotients \(Q(m)\). Pulling them back along the Galois action
gives the smallest finite Galois extensions through which all
matrix readings at precision \(m\) factor slotwise. On a wild
inertia subgroup the common kernel is exactly the subgroup
invisible to all these readings on the unit. This describes the
quotient seen on the unit even when additional information is
present on moving cohomology.

\begin{corollary}[Degrees of the generating places]\label{cor:degreebound}
Let \(H=Q/Q_{s+1}\), \(D_0=|H|\), and let \(c\) be the order
of its constant-field quotient. Write \(h\) for the genus of
one geometric component of the smooth compactification of the
connected \(H\)-cover of \(U\). Let \(b\) be the sum of the
degrees of the excluded places, including \(X\setminus U\).
Choose the first integer \(n_0\ge6\) satisfying
\[
 q^{n_0/2}> 2h+D_0\big(b+(2g+2+a)n_0\big),
                   \qquad g=g(X).
\]
The \(a\) places in Theorem~\ref{thm:order} can all be taken
of degrees between \(n_0\) and \(n_0+c-1\). For \(U=X\)
one has \(h=1+(D_0/c)(g-1)\).
\end{corollary}

\begin{proof}
For a desired element \(u\in H\), choose the unique degree \(n\)
in the interval whose geometric Frobenius has the required
constant-field image. On a fixed geometric component compose
degree-\(n\) Frobenius with the inverse deck action of \(u\),
using the deck convention in which the desired lift satisfies
\(F^n y=u y\). This preserves the component. It defines a twist
over \(\F_{q^n}\), since after a multiple of the order of \(u\)
the descent datum is ordinary Frobenius. The Weil bound gives
at least \(q^n+1-2hq^{n/2}\) fixed points. Away from the
excluded fibres their projections have the desired based
Frobenius if they have exact degree \(n\).

Each geometric base point costs at most \(D_0\) lifts. At most
\(b+an\) base points are excluded or already used. Those of
smaller degree defined over \(\F_{q^n}\) number at most
\[
 \sum_{d\mid n,\ d<n}\#X(\F_{q^d})
          \le (2g+2)nq^{n/2}.
\]
The given inequality leaves a point, since \(q^{n/2}/n\)
increases for \(n\ge6\). Repeat for each slot. In the
unramified case the genus follows by Hurwitz. At ramified
level the use of \(h\) retains the contribution of the different.
\end{proof}

\subsection{Lattices, projectors and the opposite}\label{sec:lattices}
The integral generators at \(a,a+1\) can be assembled on one
enlarged moving coefficient by adjoining inactive legs and
taking the direct sum of the coefficient realizations. A
nontrivial auxiliary \(A\) whose rank is invertible in \(\OO\)
exists for nontrivial split \(D\), so the normalized trace in
Proposition~\ref{prop:corner} is integral. Choose a nonzero dominant weight \(\mu\) and the
free Weyl lattice of highest weight \(\ell^h\mu\) for \(h\)
larger than the \(\ell\)-valuations of the positive coroot
denominators \(\langle\rho_D,\alpha^\vee\rangle\) in the
Weyl dimension formula. Each dimension factor is then one
modulo \(\ell\). For a torus use a character, and for the trivial
group use the unit. The identity \(a_0c_0=1\) splits the
integral unit directly, even on a diagonal object with torsion.
One may perform the splitting on full diagonal cohomology and
then pass to the proper kernels by constant-term compatibility.

The matrix order is obtained by starting with the identity
and adjoining products by a finite generating list until the
ascending \(\OO\)-submodule stabilizes. This terminates by
noetherianity. Reversing all arrows on the algebraic dual gives
the transposed order on the dual unit. For a specified perfect
pairing, transport that pairing before taking block decompositions
to obtain its adjoint. For any finite diagram of compatible
levels the same procedure uses the direct sum of the rational
moving actions. The common generators then intertwine all
arrows that intertwine the original words, and conversely.

After a finite splitting extension, intersect the rational
generalized spaces with the integral unit. Call their direct
sum \(N_0\). Clearing denominators and applying Smith form to
the kernels in Proposition~\ref{prop:rank} gives these saturated
lattices. A second Smith form gives the actual finite submodule
\[
                 C_{\OO}/N_0\ \subset\ N_0[1/\varpi]/N_0 .
\]
Its inverse image is \(C_{\OO}\). Hence a rational block
projector preserves the unit exactly when it preserves this
finite submodule on the indicated quotient. Membership in
\(\cB_{\OO}\) is the separate linear membership test in
\eqref{eq:integral}. Reducing that order in the endomorphism
ring uses integral words throughout. This operation is distinct
from forming new invariants over a residue field.

\paragraph{An order with several stable lattices.}
Even an integral involution swapping the two coordinate axes
does not determine the lattice inside a split two-character
space. For example, for any \(0\le b\le h_0\) the lattice
\[
       \{(x,y)\in\OO^2:x-y\in\varpi^b\OO\}
\]
is preserved both by the swap and by the diagonal order of
\eqref{eq:intropair} with difference ideal \(\varpi^{h_0}\OO\).
The sum of its intersections with the axes has colength \(b\)
in the lattice. When two is invertible the swap splits the
lattice along its own eigendirections, which are different
from the two character axes.

\contentsgroup{Infinitesimal operators and the ordinary Hecke fibre}

\section{Arithmetic degree and infinitesimal terms}\label{sec:deg}

We now work over the curve, with the characteristic-zero inputs
of Section~\ref{sec:input}. We prove Theorem~\ref{thm:degree}
on the operator algebra before taking its reduction. We assume
\(C\ne0\).

\subsection{Matrix entries before invariants}\label{sec:reg}
We use the regular coefficient to keep the entries of the moving matrices before taking invariant functions.
Following \cite[\S\S6--7, especially (6.2)--(6.3)]{VLZ}, use
left translation on the regular representation, extended through
the filtered union of its finite subrepresentations. With the
residual right translation action put
\[
  \cA=H_{\{*\},\Reg(D)}
       =\bigoplus_{V\ {\rm simple}} H(V)\otimes V^\vee,
       \qquad H(V)=H_{\{*\},V}=(\cA\otimes V)^D .
\]
The last formula extends to all finite \(V\). In particular
\(\cA^D=C\). These identities follow from the decomposition of
the regular representation and additivity.

Keep an inactive regular leg and an active \(W\)-leg. On the full
diagonal the change of \(W\)-valued functions
\[
                         F(g)\longmapsto g^{-1}F(g)
\]
converts diagonal left translation to left translation alone.
Right translation becomes right translation tensored with \(W\).
The separate argument on the active leg therefore gives a
matrix \(\mathcal R_W(\gamma)\) on \(\cA\otimes W\), natural in
\(W\). The inclusion by functions constant in the regular
variable identifies \(H(W)\) with the right invariants in these
coordinates. Indeed before the change these are the constant
functions on the regular factor, and invariants can be taken
on each finite translation module.

With two active legs the change is the tensor product of the
two changes on their respective factors. Their independent actions
commute, hence so do all entries on \(\cA\). Fusion at the same
argument gives the tensor-product law. Naturality respects all
linear relations of matrix coefficients by decomposition into
simples, and the unused leg gives the unit. It follows that for
any tuple \(\bgamma\) we have a \(D\)-equivariant algebra map
\begin{equation}\label{eq:regular}
       R=k[D^a]\longrightarrow\End_k(\cA)
\end{equation}
for conjugation on the argument variety. Its universal matrices
are the separate \(\mathcal R_W(\gamma_i)\), with the ordinary
group law for ordered words. Taking diagonal invariant vectors
and covectors gives exactly the excursion action on \(C\).
All maps commute with the retained Hecke operators.

\subsection{Algebraic monodromy from a finite moving space}
Let \(R_\infty\) be the algebra of all entries of the matrices
\(\mathcal R_W(\gamma)\) on \(\cA\). Put
\[
           M_\infty=R_\infty C,\qquad
           R=R_\infty/\operatorname{Ann}(M_\infty).
\]
Since these entries commute, an element killing \(C\) kills
\(M_\infty\). Moreover \(M_\infty^D=C\). Thus
\begin{equation}\label{eq:inj}
      R\hookrightarrow\Hom_k(C,M_\infty),\qquad R^D=\cB .
\end{equation}
The injection is linear. For equality on invariants, write a
finite expression as an image from the coordinate ring of a
finite tuple. Its image is a rational \(D\)-submodule, so
exactness of invariants lifts an invariant to an invariant.
Conversely all excursion matrices arise this way.

\begin{lemma}\label{lem:rho}
The algebra \(R\) is finitely generated. For the algebraic
monodromy group \(L\) of one finite-dimensional moving action
there is a homomorphism
\[
                         \rho:L_R\longrightarrow D_R
\]
whose evaluations on the arithmetic image are the regular
coefficient matrices over \(R\). Every simultaneous invariant
evaluated on \(\rho\) takes values in \(\cB\).
\end{lemma}

\begin{proof}
Use \(W=V\oplus V^\vee\) with \(V\) faithful. Its entries
generate \(k[D]\). On \(C\otimes W\) the inverse change of
functions of Section~\ref{sec:reg} uses only finitely many
regular types. Indeed lift a basis to finite stages, multiply by
the finitely many matrix coefficients of the change, and take
their finite translation span. Functoriality in the inactive leg
keeps the active action in this one finite stage for every
\(\gamma\). The return change of functions is fixed. Consequently
all generating entries restricted to \(C\) are linear functions
of the matrix of the active argument on one finite-dimensional
moving space \(J\). By \eqref{eq:inj} they satisfy the same linear
relations in \(R\). They span a finite-dimensional generating
space as asserted.

Take \(L\) to be the Zariski closure of the action on \(J\).
Each entry extends regularly from the arithmetic image to \(L\).
The defining equations of \(D\), the inverse relations and the
group law extend by density on \(L\) and \(L^2\). This works over
the possibly nonreduced algebra \(R\): each polynomial identity
can be expanded in a finite linearly independent family of
coefficients over \(k\). The resulting map is \(\rho\).
The same argument on tuples, or \eqref{eq:inj}, puts simultaneous
invariant evaluations in \(\cB\).
\end{proof}

All single-argument class operators generate a reduced subalgebra
of \(\cB\). At good Frobenius elements this follows from spherical
Hecke compatibility and simultaneous diagonalization: the
spherical algebra commutes with its Hilbert adjoints. On \(\Pi\)
the operators are continuous and conjugation invariant.
Chebotarev and closedness of the finite-dimensional span over
the coefficient field give the same conclusion for all
arguments. By Zariski density it holds for all of \(L(k)\).

\subsection{Contraction of geometric extensions}
Here we use the geometry of the base curve. We give the argument
for any Zariski-dense continuous arithmetic representation of
\(\Pi\) in an algebraic matrix group \(L\) defined over a finite
coefficient extension. Write \(A=R_uL\), \(\fa=\Lie A\),
and choose a Levi section of \(P=L/A\) in characteristic zero.
The group \(P\) may be disconnected.

\begin{lemma}[Weight contraction]\label{lem:contract}
There is a central cocharacter of \(P\) with nonpositive
weights on \(\fa\). Its weight-zero space is either zero or
one trivial line mapping isomorphically to the trivial summand
of \(\fa^{\rm ab}\). Conjugation by the inverse cocharacter
extends at zero to a group retraction
\begin{equation}\label{eq:contr}
                   L\longrightarrow P\times A_0,\qquad
                       A_0=1\ \text{or}\ \Ga .
\end{equation}
In the additive case one can choose its coordinate on \(\Pi\)
to be \(\deg\).
\end{lemma}

\begin{proof}
For each simple \(P\)-module \(E\) the map
\[
      \Hom_P(\fa^{\rm ab},E)\longrightarrow H^1_{\rm cont}(\Pi,E)
\]
is injective. Indeed write an element of \(L=A\rtimes P\)
as \(ap\) and project \(\log a\) to \(\fa^{\rm ab}\), then to
\(E\). This is a cocycle. A coboundary on \(\Pi\) would yield
the same algebraic identity on \(L\), and restriction to \(A\)
would force the projection to vanish.

One has \(H^1_{\rm cont}(\Pi,k)=k\,\deg\). Inflation from the
constant-field group gives the displayed line. There is no
additional class because the geometric first cohomology of
the constant sheaf on the open curve has weights at least one
\cite[Corollary~3.3.5]{Weil}. In particular the trivial type
occurs at most once in \(\fa^{\rm ab}\).

Each simple \(P\)-module is an irreducible lisse system on
\(U\). Its determinant has finite image on the geometric group.
Indeed a power of the determinant takes values in a subgroup
where the \(\ell\)-adic logarithm is injective, and the resulting
additive character factors through degree. An unramified degree
twist, using a root of a unit, makes the determinant finite.
Laurent Lafforgue's theorem \cite[Theorem~VII.6(ii)]{LL} gives
purity of weight zero for this twist. Fixing an embedding into
\(\mathbf C\), we obtain a real weight \(w(E)\) for the original
system, with eigenvalue absolute values \(q^{w(E)\deg v/2}\).

For a nontrivial simple quotient \(E\) of \(\fa^{\rm ab}\)
the nonzero cocycle class gives a fixed vector in geometric
\(H^1(U_{\overline{\F}_q},E)\). In fact if geometric invariants
are nonzero, irreducibility makes \(E\) a degree character, and
inflation from the procyclic quotient gives zero for a nontrivial
character. Otherwise there are no geometric invariants from
which to inflate. Use inflation--restriction and the degree-one
interpretation of continuous cohomology by lisse extensions.
For the normalized system the lower weight bound on ordinary
geometric \(H^1\) is one, also on the open curve. Restoring the
twist shows \(w(E)\le-1\). This step allows wild ramification at
the omitted places.

Take a positive power of the semisimple part of one good
Frobenius lying in a maximal torus of \(P^\circ\). Logarithmic
absolute values on its character lattice, divided by the degree
of that power times \((\log q)/2\), give a real cocharacter.
In a faithful \(P\)-representation impose equality of its values
on all weights within each simple summand. Impose also strict
negativity on every weight of each nontrivial simple in
\(\fa^{\rm ab}\). These rational linear conditions have the
real solution just constructed. Take a rational solution and
clear denominators. Scalarity on the faithful simple summands
implies centrality even on components. Every deeper lower
central quotient is spanned by brackets of the first quotient.
A zero-weight bracket there would use only one trivial line,
whose bracket with itself vanishes. This proves the claimed
weights on \(\fa\).

In exponential coordinates the inverse cocharacter contracts
the negative weights and preserves the zero space. Taking the
limit in the group law proves \eqref{eq:contr}. The zero space
is a trivial \(P\)-module, so the product is direct. A surviving
additive coordinate restricts to a nonzero continuous character
of \(\Pi\) by density. Rescale it using the calculation of
\(H^1_{\rm cont}(\Pi,k)\).
\end{proof}

For the \(L\) of Lemma~\ref{lem:rho}, conjugation at each
nonzero value of the cocharacter acts through the same element
of \(D(R)\) on every argument. Simultaneous invariant values are
unchanged. Taking the limit coefficient by coefficient in \(R\)
proves the asserted factorization through \(P\times A_0\).
When \(A_0=1\) extend independently of the additive variables.

\subsection{Canonical reduced section}
At each closed point \(x\) of \(\Spec R\) write
\(s_x=\rho_x|_P\). The additive factor maps to a one-parameter
unipotent subgroup of the reductive centralizer \(Z_D(s_x(P))\).
A cocharacter contracts it to the identity, by putting it in the
unipotent radical of a Borel of the connected centralizer.
Consequently the simultaneous invariant values at \(x\) are
those of \(s_x\) alone. Every character of \(\cB\) occurs at some
such \(x\): a nonzero primitive idempotent of \(\cB\) remains
nonzero in \(R\) and cannot vanish at all its closed points.

\begin{lemma}\label{lem:rigid}
Over each completed local ring \(\widehat R_x\), the map
\(\rho|_P\) is conjugate to the constant map \(s_x\).
Evaluations restricted to \(P\) generate the unique reduced
section of \(\cB\to\cB_{\rm red}\).
\end{lemma}

\begin{proof}
Given a conjugation modulo \(\fm_x^j\), lift it one order by
smoothness of \(D\). After multiplying the conjugated map by
the inverse of the constant map, the error is a regular
\(1\)-cocycle of \(P\) with coefficients in
\(\fd\otimes\fm_x^j/\fm_x^{j+1}\) under \(\Ad s_x\), where
\(\fd=\Lie D\). This cocycle is a coboundary by linear
reductivity: its affine action has a fixed point by splitting
the associated extension of the trivial representation.
Conjugation in the square-zero kernel removes the error.
Induction gives compatible conjugations to every order.

Thus invariant evaluations on \(P\) are constant in every such
completion. The map from \(R\) to the product of the completions
is injective by localization and Krull intersection. The algebra
of these evaluations is reduced, and it surjects onto
\(\cB_{\rm red}\) by the preceding pointwise calculation.
Idempotents lift uniquely in a commutative artinian algebra
modulo its radical. Since the residue fields are \(k\), this
proves uniqueness of the section.
\end{proof}

In particular the degree-zero evaluation of each operator is
its semisimple part on \(C\). It is independent of the Levi
section and the finite moving realization. For a tuple of
geometric arguments it already equals the whole operator.
This assertion keeps the common position of the arguments
inside the reductive quotient.

\subsection{One Lie algebra variable for all legs}
Fix a character \(\sigma\), its idempotent \(e_\sigma\), and a
representative \(s:P\to D\) from a closed point of
\(R_\sigma=e_\sigma R\). Put \(Z=Z_D(s(P))\), \(\fz=\Lie Z\).
All representatives at closed points of this factor are
conjugate to \(s\), by the simultaneous closed-orbit argument
of Proposition~\ref{prop:rank} and density. Choose
\(\mathbf p\in P^a\) whose images on a faithful representation
span its image algebra. Then \(s(\mathbf p)\) has closed orbit
and stabilizer exactly \(Z\).

Write \(X_0=d\rho|_{\Ga}(1)\) when the additive factor survives,
and zero otherwise. On the factor \(R_\sigma\),
\(\rho(1,t)=\exp(tX_0)\). Indeed the group law gives the
differential equation for this exponential, and the regular
matrix on the affine line is polynomial. Comparing coefficients
shows \(X_0\) is nilpotent in the faithful matrix representation
over \(R_\sigma\). After the conjugation of Lemma~\ref{lem:rigid}
it belongs to \(\fz\) over that completion.

\begin{proposition}[Infinitesimal quotient]\label{prop:inf}
There is a surjection
\[
    k[\fz]^Z/\mathcal I_s\twoheadrightarrow \cB_\sigma,\qquad
    \mathcal I_s=
    \big( [t^j] f(s(p)\exp(tY)):
          j\ge1,\ p\in P(k),\ f\in k[D]^D\big).
\]
Here \(Y\) is the universal element of \(\fz\) and the displayed
exponential in \(Y\) is formal.
\end{proposition}

\begin{proof}
Extend an invariant polynomial on \(\fz\) to \(\fd\) by a
\(Z\)-equivariant projection. Transport it over the closed orbit
of \(s(\mathbf p)\) by conjugation. This gives a regular invariant
on \(D/Z\times\fd\), since different choices of a translating
element differ by \(Z\). Lift it to an invariant on
\(D^a\times\fd\) by exactness of invariants. Evaluate on
\((\rho(\mathbf p),X_0)\). The result belongs to
\(R_\sigma^D=\cB_\sigma\). In each completion it is precisely
evaluation on the conjugated \(X_0\). Two conjugations there
differ by \(Z\), so joint injectivity of completions proves
independence of choices and the algebra law.

For any simultaneous invariant, coefficients of
\[
     f\big(s(p_1)\exp(t_1Y),\ldots,s(p_a)\exp(t_aY)\big)
\]
are \(Z\)-invariant polynomials in the same \(Y\), homogeneous
of degree \(\sum_i j_i\) at multi-index \((j_i)\). Their images
are the corresponding coefficients of the factored operator.
This proves surjectivity. For a single argument the reduced
algebra of class tests acts by scalars on the block, and its
values at closed points are independent of \(t\). Hence every
positive coefficient of such a test maps to zero.
\end{proof}

\subsection{Uniform bounds and projectors}
At \(p=1\) the ideal \(\mathcal I_s\) contains all restrictions
of homogeneous positive-degree adjoint invariants on \(\fd\).
Indeed the associated graded at the identity of \(D\) is
\(\Sym(\fd^\vee)\). Lift the invariant of degree \(j\) into the
\(j\)-th power of the identity ideal by exactness of invariants,
and take the \(t^j\) coefficient on \(\exp(tY)\).

Choose a Cartan \(\ft_Z\) of \(Z^\circ\) inside a Cartan
\(\ft_D\) of \(D\). Chevalley restriction identifies \(k[\fz]^Z\)
with \(k[\ft_Z]^{W'}\), where \(W'\) includes the components
acting through the normalizer of the Cartan in \(Z\). Averaging
coefficients of relations over \(W'\) identifies the quotient by
the preceding restrictions with the invariant part of
\[
               k[\ft_Z]/\big(k[\ft_D]^{W_D}_+\big).
\]
Here the notation means the ideal generated by restriction.
This graded ring is a quotient of the ordinary Weyl coinvariant
algebra, since restriction of the polynomial rings is onto.
For basic degrees \(d_i\) the latter has Hilbert series
\(\prod_i(1+t+\cdots+t^{d_i-1})\), dimension \(|W_D|\), and
top degree \(\sum_i(d_i-1)=h\) \cite[Ch.~V]{Bou}. Central
linear generators contribute zero to \(h\).
The positive ideal therefore has zero \((h+1)\)-st power,
and the same holds for the radical on each block.
The homogeneous coefficient calculation kills all additive terms
of total degree greater than \(h\), independent of arity.
This completes the proof of Theorem~\ref{thm:degree}.

\begin{proposition}[Bounds at a specified centralizer]\label{prop:relbound}
Let \(T\subset Z^\circ\) be the torus of \(\ft_Z\), and set
\(M=Z_D(T)\). Write \(h_M,h_Z\) for the numbers of positive
roots of \(M,Z^\circ\), respectively. With \(W'\) acting
faithfully on \(\ft_Z\), put \(b_\sigma=h-h_M-h_Z\). Then
\[
  \dim\cB_\sigma\le\frac{|W_D|}{|W_M|\,|W'|},\qquad
  (\rad\cB_\sigma)^{b_\sigma+1}=0 .
\]
On this block the total additive degree is at most \(b_\sigma\).
In particular all elliptic labels have scalar blocks, for
every split reductive group at every allowed level.
\end{proposition}

\begin{proof}
Let \(C_D\) be the Weyl coinvariant algebra of \(\ft_D\) and
let \(B_T\) denote the displayed quotient of \(k[\ft_Z]\)
above. In \(W_D\) take the subgroup preserving \(\ft_Z\)
and inducing an element of \(W'\). Its kernel on \(\ft_Z\)
is \(W_M\), and it surjects onto \(W'\). Indeed a representative
in \(N_Z(T)\) takes the chosen ambient maximal torus to another
maximal torus of \(M\), and conjugating back in \(M\) fixes
\(T\) pointwise. Restriction therefore gives a surjection
from the invariants of \(C_D\) under this subgroup onto
\(B_T^{W'}\). The ungraded coinvariant representation is regular
\cite[Ch.~V]{Bou}, giving the dimension bound.

Write \(\Delta_M,\Delta_Z\) for the products of positive
roots in the respective Cartans. Multiplication by
\(\Delta_M\) is injective on \(C_D^{W_M}\) into \(C_D\), with
degree shift \(h_M\). Indeed lift an invariant class by averaging.
If its product lies in the ideal of positive \(W_D\)-invariants,
alternate the coefficients in such an expression over \(W_M\).
Every alternating coefficient is divisible by \(\Delta_M\),
by vanishing on the reflecting hyperplanes. Cancelling gives
the original ideal membership. Thus \(C_D^{W_M}\), and hence
its quotient \(B_T\), has top degree at most \(h-h_M\).

Apply the same argument in \(k[\ft_Z]\) to the ideal generated
by the restricted ambient invariants, now alternating for
\(W_{Z^\circ}\). Multiplication by \(\Delta_Z\) injects
\(B_T^{W_{Z^\circ}}\) into \(B_T\) with shift \(h_Z\).
This gives the claimed bound on \(B_T^{W'}\). The coefficient
calculation in Proposition~\ref{prop:inf} proves the degree and
radical assertions. At an elliptic label \(T\) is central in
\(D\), so \(M=D\) and \(b_\sigma=0\).
\end{proof}

For a finite separating list of tests let \(T_i^0\) be the
matrices obtained by setting degrees to zero. For each candidate
\(\sigma\) and each other candidate \(\tau\) choose a test
\(i=i(\tau)\) with distinct scalar values. Then
\begin{equation}\label{eq:projector}
 e_\sigma=\prod_{\tau\ne\sigma}
   \frac{T_i^0-\tau(T_i)\id}{\sigma(T_i)-\tau(T_i)},
                \qquad m(\sigma,e)=\tr_C(e e_\sigma)
\end{equation}
for any commuting ordinary idempotent \(e\). On each joint
generalized space the factors have their scalar values, proving
the formula also for an absent candidate. The operators \(T_i^0\)
can equivalently be obtained by Jordan decomposition on the
unit. The denominators in \eqref{eq:projector} explain the lattice
test of Section~\ref{sec:lattices}.

\section{The ordinary Hecke fibre}\label{sec:ordinaryfibre}

Gaitsgory, Lin and Reeves \cite[Theorem~3.7.2 and
Corollary~3.7.3]{GLiR} identify global functions on the
arithmetic stack with their restriction to the geometrically
semisimple locus and prove classicality, integrality and
normality on each component. Our question concerns the
finite-dimensional operator image \(\cB\) on the cusp space.
Which nilpotent actions survive after the ordinary eigenvalues
are fixed? Reducedness of a source algebra alone cannot settle
this question for a quotient. Proposition~\ref{prop:inf}
uses the action of single-argument classes to impose equations,
and we now extract their consequences
at a prescribed Satake point. Proposition~\ref{prop:alljets}
recovers the entire ideal of single-argument relations from
finitely many good places and the identity.

\subsection{An ordinary type and one Satake class}

Let \(\cH\subset\cB\) be the image of the spherical Hecke
operators at good places. It is split and reduced. For an
occurring character \(\chi\) of \(\cH\), the operator algebra
on its ordinary eigenspace \(C[\chi]\) is
\[
  \cB[\chi]=\cB\otimes_{\cH,\chi} k
            =\prod_{\sigma\mid\chi}\cB_\sigma .
\]
Indeed the idempotent of \(\chi\) cuts out both sides and the
action of \(\cB\) on \(C\) is faithful. The same description
applies if we prescribe just the spherical character at one
good place. A reduced fibre may still have several distinct
global labels.

Fix one such place with semisimple Satake representative \(u\)
in a maximal torus \(T\subset D\), and write \(W=W(D,T)\).
Via a complex realization define \(\nu\) by
\[
       \langle\eta,\nu\rangle=\log_{q_v}|\eta(u)|
                        \qquad(\eta\in X^*(T)).
\]
Write \(L_\nu\) for the Levi with roots vanishing on \(\nu\),
\(W_\nu\) for its Weyl group and \(h_\nu\) for its number of
positive roots. We may choose a representative of the class
separately on each block. The numbers below are invariant
under these choices.

\begin{theorem}[One Satake class]\label{thm:satake}
On the ordinary Hecke fibre, even when only the class of \(u\)
is fixed, one has
\[
             (\rad\cB[\chi])^{h_\nu+1}=0 .
\]
Every additive degree on this fibre is at most \(h_\nu\).
If \(Z_D(u)\) is a maximal torus, the entire fibre is reduced,
regardless of \(\nu\).

More precisely, put \(W_u=\operatorname{Stab}_W(u)\) and let
\(T_*\subset T\) be the connected fixed torus of \(W_u\).
One can replace \(L_\nu\) in the two bounds by
\(L_*=Z_D(T_*)\), which is contained in \(L_\nu\).
On a block let \(S\) be a maximal torus of \(Z^\circ\) in
\(T\), put \(M_*=Z_{L_*}(S)\), and let \(W'\) be as in
Proposition~\ref{prop:relbound}. Then
\begin{equation}\label{eq:satakerefined}
 \dim\cB_\sigma\le\frac{|W_{L_*}|}{|W_{M_*}|\,|W'|},
 \qquad
 b_\sigma(u)=h_{L_*}-h_{M_*}-h_Z
\end{equation}
gives an upper bound \(b_\sigma(u)\) for additive degree and
\(b_\sigma(u)+1\) for the nilpotence index of the radical.
The same refined bounds hold with \(L_\nu\) in place of
\(L_*\) and \(Z_{L_\nu}(S)\) in place of \(M_*\).
\end{theorem}

\begin{proof}
\emph{The jet relations.}
For a block choose \(u=s(p)\) with \(p\in P(k)\) semisimple
by taking the semisimple part of the projected Frobenius.
Jordan decomposition commutes with the homomorphism \(s\).
As \(u\) centralizes \(S\), one can take \(T\) containing both,
by connectedness of the centralizer of a torus. Put
\(\ft=\Lie T\) and \(\mathfrak a=\Lie S\).
For every homogeneous \(F\in k[\ft]^{W_u}\) of degree \(j>0\),
there exists a global class function \(f\) with
\[
               [t^j]f(u\exp(tY))=F(Y)\quad(Y\in\ft).
\]
Indeed prescribe \(F(\log(u^{-1}x))\) through degree \(j\)
at \(u\), using the formal logarithm on the torus. This jet
is \(W_u\)-invariant. Transport it to the distinct points of
the Weyl orbit, lift the finite jets simultaneously by the
Chinese remainder theorem, and average the lift over \(W\).
Group Chevalley restriction \(k[D]^D=k[T]^W\) supplies \(f\).
Thus the restrictions of all these \(F\) to \(\mathfrak a\)
are relations in Proposition~\ref{prop:inf}. In particular
if \(W_u=1\) all linear coordinates are relations after
restriction. This holds for a strongly regular class, since
a representative in the normalizer fixing \(u\) then belongs
to \(T\).

\emph{The two Levis.}
The inclusions
\[
              W_u\subseteq W_{L_*}\subseteq W_\nu
\]
follow because \(W_{L_*}\) fixes \(T_*\) pointwise and
\(\nu\in X_*(T_*)\otimes\mathbf R\). Also
\(Z\subseteq Z_D(u)\subseteq L_*\). For the second inclusion,
every root \(\alpha\) of \(Z_D(u)^\circ\) satisfies
\(\alpha(u)=1\), so its reflection fixes \(u\) and
\(\alpha\) vanishes on \(T_*\). Every component of \(Z_D(u)\)
has a representative normalizing \(T\), by conjugacy of
maximal tori in its identity component. This representative
acts through \(W_u\) and centralizes \(T_*\) as well.

For \(J=L_*\) or \(L_\nu\), the jet calculation therefore
kills the positive \(W_J\)-invariants restricted to
\(\mathfrak a\). These restrictions are \(W'\)-invariant:
a representative in \(N_Z(S)\) can be adjusted by
\(Z_J(S)\) to normalize \(T\), without changing its action
on \(S\). Averaging coefficients of relations over \(W'\)
identifies the resulting source of the surjection onto
\(\cB_\sigma\) with
\[
    \left(k[\mathfrak a]/
          (k[\ft]^{W_J}_+|_{\mathfrak a})\right)^{W'}.
\]
It is the invariant part of a quotient of the coinvariant
algebra of \(W_J\), whose top degree is \(h_J\).

Finally the proof of Proposition~\ref{prop:relbound} applies
inside \(J\). The normalizer subgroup mapping onto \(W'\)
has kernel \(W_{Z_J(S)}\). Alternation first for that kernel
and then for \(W_{Z^\circ}\) subtracts \(h_{Z_J(S)}\) and
\(h_Z\) from the degree bound. This proves
\eqref{eq:satakerefined}. The images of the positive ideal
form the radical since the ideal is nilpotent with scalar
quotient. The additive coefficients are homogeneous in the
same grading. Taking the product over labels proves the
assertions on the ordinary fibre.
\end{proof}

\begin{corollary}[Minimal adjoint fixed space]\label{cor:minimal}
If \(S\subseteq Z(L_\nu)^\circ\) on a block, then
\(\cB_\sigma=k\). In particular this holds when \(Z^\circ\)
is a one-dimensional torus and \(\nu\ne0\) lies on its
cocharacter line.

Suppose now that \(D\) is semisimple and the ordinary classes
at good places are supplied by a semisimple arithmetic system
\(\sigma_0=\rho_0\lambda(q^{\deg/2})\), where \(\rho_0\)
is pure of weight zero and commutes with \(\lambda\).
Write \(L=Z_D(\lambda)\). If
\[
                  \fd^{\sigma_0}=\Lie Z(L)^\circ ,
\]
the full excursion image on this ordinary fibre is reduced.
This includes the long-root types of Paper I
\cite[Proposition~17.1 and Theorem~17.2]{I} at every finite
level where the good classes agree.
\end{corollary}

\begin{proof}
In the first case \(Z_{L_\nu}(S)=L_\nu\), so the degree
bound is zero. For the second assertion take an occurring
label \(\sigma\) and conjugate its semisimple Frobenius at
one good place to that of \(\sigma_0\). The adjoint
representations are isomorphic by Chebotarev and
semisimplicity. An intertwiner preserves the grading by
\(\lambda\), since each grade is the sum of generalized
eigenspaces with a specified absolute eigenvalue at this
place. Thus \(\sigma\) centralizes \(\lambda\), first in
the adjoint group and then in \(D\) by finiteness of the
centre. Its fixed Lie algebra contains \(\Lie Z(L)^\circ\)
and has the same dimension by the intertwiner. Consequently
\(Z_D(\sigma)^\circ=Z(L)^\circ\), and \(L=L_\nu\).
This is precisely the grading transport of Paper I, applied
here to all labels over the good Hecke classes. For an elliptic
long-root enhancement the common centralizer of the pure
factor and the root triple is finite, so the fixed space is
the central line as in the contact calculation there.
\end{proof}

For the distinction between the evaluation algebra on a local
model and its image on the cusp, see the primitive quadric of
Paper I \cite[Theorem~12.5]{I}. On the punctured model one
matching coordinate can have a long Jordan block even when
the resulting cuspidal action is scalar.

\subsection{All single-argument relations}
The one-place bound uses part of the ideal \(\mathcal I_s\).
We determine the full ideal before taking its image on cuspidal
functions. Even when that image is reduced, the quotient by
these relations can have a nonzero nilpotent.

\begin{proposition}[Finite determination of the jet ideal]
\label{prop:alljets}
Fix a label and keep \(S,T,\mathfrak a,\ft,W'\) fixed.
At each good place move \(\sigma(F_v)^{\rm ss}\) into \(T\)
by conjugation in \(Z_D(S)\), obtaining \(u_v\). In
\(A=k[\mathfrak a]^{W'}\) put
\[
  J_v=\big(k[\ft]^{W_{u_v}}_+|_{\mathfrak a}\big),\qquad
  J_0=\big(k[\ft]^W_+|_{\mathfrak a}\big).
\]
Under Chevalley restriction the ideal of
Proposition~\ref{prop:inf} satisfies
\[
  \mathcal I_s=\sum_{v\ {\rm good}}J_v
              =J_0+\sum_{v\in B}J_v,\qquad
  |B|\le \dim_k(A/J_0)-\dim_k(A/\mathcal I_s).
\]
In particular at most \(|W|/(|W_{Z_D(S)}|\,|W'|)-1\)
places in addition to the identity suffice. Any prescribed
finite set of places can be avoided.
\end{proposition}

\begin{proof}
For fixed \(f\in k[D]^D\) and \(j\ge1\),
the coefficient
\[
 p\longmapsto [t^j]f(s(p)\exp(tY))
\]
is a regular function on \(P\) valued in the degree \(j\)
part of \(k[\fz]^Z\). It is constant on conjugacy classes
of \(P\) since \(Y\) centralizes \(s(P)\). Its values on
projected good Frobenius elements span all its values.
Indeed any linear functional killing those values vanishes
on the arithmetic image by Chebotarev and continuity, hence
on \(P\) by Zariski density.

Restrict to \(Y\in\mathfrak a\). The unipotent part of
\(s(p)\) commutes with both its semisimple part and \(S\).
It can be contracted by a cocharacter in their common
centralizer, a reductive group, so it leaves every coefficient
unchanged when removed. Conjugation into \(T\) now leaves
\(Y\) fixed. At \(u_v\) each positive Taylor coefficient on
\(\ft\) is \(W_{u_v}\)-invariant. Conversely the jet lifting
in Theorem~\ref{thm:satake} realizes every such homogeneous
invariant. In particular the restrictions used to define
\(J_v\) belong to \(A\), independently of the conjugation.
This proves the first equality.

Every \(J_v\) contains \(J_0\). Starting at \(J_0\), add a
place whose ideal increases the current sum whenever it is
strictly smaller than \(\mathcal I_s\). Each step lowers the
quotient dimension by at least one. The coinvariant calculation
of Proposition~\ref{prop:relbound} bounds the initial dimension,
and constants survive throughout.
\end{proof}

Thus one can combine places before taking a degree bound.
For example, if the restrictions of the linear forms in
\((\ft^\vee)^{W_{u_v}}\) together span \(\mathfrak a^\vee\),
then \(W'\) acts trivially on \(\mathfrak a\) and
\(\cB_\sigma=k\). Indeed each restricted form is invariant
under \(W'\) and belongs to \(\mathcal I_s\). In general the
formula computes the source of the surjection in
Proposition~\ref{prop:inf}. Its kernel on the cusp space may
impose further relations.

\paragraph{Semisimple image and completed ideal.}
Put \(H=s(P)\). For \(p\in H\) semisimple, conjugate it into
\(T\) inside \(Z_D(S)\) and denote the resulting Weyl stabilizer
by \(W_p\). The argument just given also yields
\[
   \mathcal I_s=\sum_{p\in H\ {\rm semisimple}}
          \big(k[\ft]^{W_p}_+|_{\mathfrak a}\big)
        \quad\text{in } A .
\]
Indeed the proof computes every coefficient on \(P\) before
restricting to good places. If \(H\) is connected, take a maximal
torus \(S_H\) of \(H\) with \(S_H S\subset T\).
Conjugation in \(H\) fixes \(S\) pointwise. A generic element
of \(S_H\) has stabilizer the pointwise stabilizer of \(S_H\),
namely the Weyl group of \(L=Z_D(S_H)\). Every other stabilizer
on this torus contains that group. Hence its one summand suffices.
The coinvariant calculation gives dimension at most \(|W_L|\)
and radical exponent at most \(1+|\Phi_L^+|\).

This formula also computes the completed ideal of single-argument
differences in the degree family of Paper I \cite[Proposition~4.2]{I}.
The image of \((\sigma,\deg)\) is Zariski dense in \(H\times\Ga\).
Indeed its Zariski closure surjects on both factors, and a trivial
kernel over \(H\) would give a surjection from a reductive group
with finitely many components to \(\Ga\). Modulo any power of
the maximal ideal, \(f(p\exp(tY))-f(p)\) is polynomial in \(t\)
with coefficients regular in \(p\), since homogeneous generators
of the invariant ring have bounded degrees. Density and polynomial
interpolation recover each positive coefficient. Ideals in the
complete noetherian local ring are closed. Thus completion gives
the same quotient, which already has finite length.

\subsection{Single-argument bounds at finite level}

\begin{corollary}[Classical single-argument quotients]\label{cor:class}
For general linear, symplectic or odd special orthogonal \(D\)
one has \(k[\fz]^Z/\mathcal I_s=k\), so all joint generalized
spaces are eigenspaces. For even special orthogonal \(D\) this
quotient is either \(k\) or \(k[\varepsilon]/(\varepsilon^2)\).
The local operator image is a quotient of it.
\end{corollary}

\begin{proof}
In the standard representation decompose \(V=\bigoplus_i S_i\otimes M_i\)
into distinct simple \(P\)-types and their multiplicities. Write
\(Y=\bigoplus_i1\otimes Y_i\) for \(Y\in\fz\).
The positive coefficients of the single-argument trace in
Proposition~\ref{prop:inf} kill
\[
             \sum_i\tr_{S_i}(p)\tr(Y_i^j),\qquad j\ge1 .
\]
The characters of the \(S_i\) are independent even for
disconnected \(P\): the linear span of its matrices on their
sum is a semisimple algebra with precisely these inequivalent
simple factors, so one can test on the separate factor identities.
Thus all positive power traces on every \(M_i\) vanish.

In general linear type the centralizer is a product of general
linear groups. In the full isometry group it has general linear
factors on dual pairs and orthogonal or symplectic factors on the
multiplicities of self-dual types. Power traces generate the Lie
invariants on each of these factors, by restriction to the Cartan
and Newton identities, using the full orthogonal sign changes.
In odd orthogonal dimension multiplying a determinant-minus
isometry by \(-1_V\) does not change conjugation. This proves
the first assertion.

In even orthogonal dimension let \(J\) index the orthogonal
multiplicity factors with odd \(\dim S_i\). Their determinant
signs have product one. Before imposing component invariance,
each even-dimensional orthogonal multiplicity space contributes
a possible Pfaffian in addition to the traces. Its square is a
polynomial in the traces and its sign is the corresponding
determinant. The parity vector of an invariant product is either
zero or the indicator of \(J\). The latter gives an extra
monomial only when \(J\ne\varnothing\) and all the indicated
spaces have Pfaffians. Modulo the power traces its square
vanishes. This proves the claimed quotient.
\end{proof}

\begin{example}[A double point before taking cuspidal support]
For the invariant-theoretic calculation take \(P=\mathrm{PGL}_4\)
acting by the adjoint representation on \(V_0=\mathfrak{sl}_4\),
and trivially on an orthogonal plane \(L_0\). Its centralizer on
\(V_0\otimes L_0\) in \(\mathrm{SO}_{30}\) is
\(\mathrm{SO}(L_0)\), since \(\dim V_0=15\) is odd. The formal
ring is \(k[[x]]\). A generic torus element of \(P\) has a
three-dimensional fixed space on \(V_0\). On the resulting
six-dimensional orthogonal fixed space, the infinitesimal
direction \(1\otimes x\) has zero linear invariant. On every
other pair of reciprocal eigenspaces the corresponding general
linear block has trace zero in this direction. By
the preceding stabilizer formula, the single-argument ideal has no
linear part. The ambient quadratic invariant restricts to a
nonzero multiple of \(x^2\). Thus the quotient is a double point.

Choose a skew endomorphism \(A\) of \(V_0\) with nonisotropic
kernel line and rank \(14\). Irreducibility gives \(\End(V_0)\)
as the span of \(P\), so \(A\) is a linear combination of
\(p_i-p_i^{-1}\). Give these arguments additive degree zero
and an extra identity argument degree one in \(P\times\mathbf G_a\).
The simultaneous Pfaffian of the resulting sum of skew parts
has linear term given by the perturbation \(2(1\otimes x)\)
of \(A\otimes1\) on its two-dimensional kernel. This term is
nonzero. Density transfers the detection to Weil tuples whenever
this image occurs. This example concerns the ideal of evaluations.
In the hyperspecial setting of Paper I \cite[Corollary~8.6]{I}
the actual cuspidal image is reduced.
\end{example}

\subsection{Seven-dimensional traces for split \texorpdfstring{\(G_2\)}{G2}}

\begin{theorem}[Finite-level semisimplicity for \(G_2\)]\label{thm:g2finite}
For split \(G_2\) at every finite level in
Section~\ref{sec:input}, each joint generalized excursion
space is an eigenspace. More precisely, for every reductive
image \(H=s(P)\subset D=G_2\), the positive coefficients of
the seven-dimensional trace alone kill the positive ideal
of \(k[\fz]^Z\) in Proposition~\ref{prop:inf}.
\end{theorem}

\begin{proof}
Let \(V\) be the seven-dimensional representation. Write
\(V=\bigoplus_i S_i\otimes M_i\) for the \(H\)-isotypic
decomposition. As in Corollary~\ref{cor:class}, character
independence supplies every positive power trace on each
\(M_i\). Restrict to a maximal torus \(T\) of \(Z^\circ\).
We check that these polynomials generate the positive ideal
of \(k[\Lie T]^{W'}\), where \(W'\) includes the components
of \(Z\). Rank zero is immediate.

Recall the root coordinates on a maximal torus of \(D\).
The weights of \(V\) are zero and the three short weights
and their negatives. Denote the three characters by \(X,Y,Z_1\)
with \(XYZ_1=1\), and their differentials by \(x,y,z\)
with \(x+y+z=0\). The Weyl group permutes the three coordinates
and changes their signs together. These descriptions follow
from the short-root hexagon and the Weyl character formula.

\emph{Rank two.}
Here \(H\) is contained in \(T\) since it centralizes this
maximal torus of \(D\). The group \(W'\) is the pointwise
stabilizer of \(H\) in the Weyl group, since any representative
of such a Weyl element centralizes \(H\). Write \(a,b,c\)
for the restrictions of \(X,Y,Z_1\) to \(H\). The available
power sums group the seven weights by equal restricted
characters, including inverse characters on the negative
weights.

If all three agree, their common value has cube one.
For a nontrivial value the stabilizer is the permutation
group, and the sums of squares and cubes generate the
invariants. For the trivial value the stabilizer also
contains common negation. The sums of squares and sixth
powers suffice: writing \(p_i=x^i+y^i+z^i\), one has
\(p_6=p_2^3/4+p_3^2/3\).
If just two agree, say \(a=b\ne c\), and \(a^2\ne1\),
the stabilizer is the transposition of \(x,y\).
The \(a\)-space supplies \(x+y\) and \(x^2+y^2\), since
\(c=a^{-2}\ne a^{-1}\). If \(a^2=1\), then \(c=1\)
and common negation also acts. The sums \(x^2+y^2,z^2\)
generate in this case.

Suppose the three are distinct. If \(a=b^{-1}\), then
\(c=1\) and the stabilizer is generated by negation followed
by that transposition. The \(a\)-space gives \(x-y\)
and the trivial space supplies \(2z^2\). If all three are
self-inverse, the stabilizer is common negation and
\(x^2,y^2,z^2\) generate the even ring. In the remaining
case no two are inverse and at least two are not self-inverse.
Their linear traces give two independent coordinates. This
exhausts rank two.

\emph{Rank one.}
The total square trace is a nonzero quadratic on \(\Lie T\):
on a nonzero integral cocharacter it is a nonzero sum of
integer squares. This suffices if \(W'\) contains inversion.
Suppose all linear multiplicity traces vanish. We show that
inversion must then occur.

The centralizer of \(T\) in \(D\) cannot be a torus, since
it contains \(H\) and this would give rank two for \(Z\).
Thus \(T\) is a wall torus. Its centralizer is a maximal
Levi \(\GL_2\). Indeed the primitive wall cocharacter is the
coroot of the perpendicular root. Together with the derived
coroot of the Levi it generates a sublattice of index two,
with integral half-sum. In \(V\) the weight-one space \(U\)
is the standard two-space of this Levi, with weight-minus-one
space \(U^\vee\). For the long coroot the other weights are
zero. For the short coroot the remaining spaces are a zero
line and the lines \(\det U,(\det U)^{-1}\) of weights
\(2,-2\). These lists follow by pairing the short roots with
the two coroots.

The restriction of \(U\) to \(H\) is irreducible, since
otherwise reductivity puts \(H\) in a torus. Vanishing of
the linear traces says that the signed sum of the \(T\)-weights
with coefficients in the representation ring of \(H\)
vanishes. Its two-dimensional simple terms force
\(U|_H\simeq U^\vee|_H\), since the determinant terms have
dimension one. A representative of the longest Weyl element
normalizes the Levi and acts on its standard representation
by the contragredient up to isomorphism, as is seen on the
torus. By this self-duality one can multiply the representative
by an element of the Levi so that it centralizes \(H\) pointwise:
the standard representation is faithful and realizes every
change of basis. It still inverts \(T\). Thus either a linear
trace generates the coordinate ring or the quadratic suffices.
This proves the assertion in every rank.
\end{proof}

\begin{corollary}[Generation by standard traces]\label{cor:traceonly}
For split \(G_2\) at arbitrary finite level, the
characteristic-zero excursion image on the cusp space is
generated by the seven-dimensional spherical trace operators
at good places outside any prescribed finite set.
\end{corollary}

\begin{proof}
Equality of these traces identifies the two semisimple standard
representations by Chebotarev. By \cite[Theorem~1]{Gri}, a
general linear conjugation on a subset of \(G_2(\mathbf C)\)
is realized there by a single \(G_2\)-conjugation whenever
its image also lies in \(G_2\). Apply this after identifying
the coefficient field with \(\mathbf C\). Thus the traces
separate the simultaneous labels. By
Theorem~\ref{thm:g2finite} the image is reduced, so interpolation
on this finite set gives the whole algebra. The dimensions
of the individual spaces of level vectors need not be one.
\end{proof}

For the two root families of Paper I
\cite[Theorem~13.3 and Corollary~16.2]{I}, these traces
select one hyperspecial cusp line at a central zero and
no cusp otherwise. For an initially occurring cusp the full
ordinary type after a finite separable cover has one discrete
line if the complementary rank-two system stays irreducible
and none if it splits \cite[Theorem~20.6]{I}.

\contentsgroup{Sharpness and integral congruences}

\section{Sharp separation in even orthogonal groups}\label{sec:sharp}

We prove Theorem~\ref{thm:sharp} and compute the exact integral
order of the pair. All arguments in this section are simultaneous
group arguments, with the common identity leg implicit. For
the role of polarized Pfaffians in special orthogonal
pseudocharacters and the distinction between individual and
simultaneous conjugacy see \cite[\S\S2--3]{Weidner}.

\subsection{Orientation on a finite image}
Let \(V\) be even-dimensional orthogonal over \(k\), and let
\(j\in\mathrm O(V)\) have determinant \(-1\). Given a finite
image parameter \(\sigma\) in \(\SO(V)\), write
\(\sigma'=\Ad(j)\sigma\). A tuple and its transform under \(j\)
are simultaneously special orthogonal conjugate if and only if
the full orthogonal centralizer of the tuple contains an element
of determinant \(-1\). Indeed composition with \(j^{-1}\)
changes one condition to the other.

\begin{lemma}[Subgroup criterion]\label{lem:orientation}
Let \(H\) be generated by the image of a tuple. The two
orientations give identical values for every invariant function
on this tuple exactly when \(V|_H\) has an odd-dimensional
simple constituent of symmetric type. Otherwise the tuple can
be separated by a Pfaffian of a linear combination of skew
parts of words in its entries.
\end{lemma}

\begin{proof}
A non-self-dual pair of simple types contributes a general linear
multiplicity group acting by \(B,B^{-t}\), of total determinant
one. A simple of alternating type contributes a symplectic
multiplicity group of determinant one. A symmetric-type simple
\(S\) gives an orthogonal multiplicity factor, whose determinant
on the isotypic space is the multiplicity determinant raised
to \(\dim S\). Each such factor has a reflection. This proves
the criterion for conjugacy.

For the separating function suppose no such odd simple occurs.
The image of \(k[H]\) is the product of the full endomorphism
algebras on the distinct simple types, acting trivially on
their multiplicities. It is stable under adjunction. On a
dual pair use \(1,-1\). On a symmetric simple of even dimension
choose an invertible skew-adjoint endomorphism by choosing a
nondegenerate alternating form. On an alternating simple take
the endomorphism with blocks \(1,-1\) in a symplectic basis.
Together these give an invertible skew-adjoint element of the
image algebra. Taking skew parts expresses it as a linear
combination of \(h-h^{-1}\), \(h\in H\), hence of skew parts
of words. Convert the resulting endomorphism to an alternating
form by the given symmetric pairing. Its Pfaffian in a fixed
orientation is nonzero and changes sign under \(j\), as required.
\end{proof}

In particular the minimum arity of a distinguishing test, when
the full image distinguishes the orientations, is the least
number of generators of an image subgroup on which all
odd-dimensional symmetric simple constituents disappear.
The criterion allows arbitrary invariant functions at every
smaller arity.

\subsection{Finite groups with prescribed threshold}
Let \(A\) be finite abelian and \(G_0=A\rtimes\langle s\rangle\)
with \(s^2=1\) acting by negation. For a character \(\xi\)
with \(\xi^2\ne1\) use the hyperbolic plane \(V_\xi\) with
\[
 a\longmapsto
  \begin{pmatrix}\xi(a)&0\\0&\xi(a)^{-1}\end{pmatrix},
 \qquad s\longmapsto\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad B_\xi=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
This is a symmetric simple, since the reflection exchanges the
two distinct lines. The isomorphism class determines \(\xi\)
up to inversion. Use \(L\) characters distinct up to inversion,
generating the character group. Then \(V=\bigoplus_\xi V_\xi\)
is faithful with orthogonal centralizer the independent plane
signs. They all have determinant one. Since \(\det s=(-1)^L\),
we take \(L\) even.

If a tuple of length \(a\) generates \(H\), the subgroup
\(A\cap H\) is generated by at most \(a\) translations. Indeed
if a reflection occurs, multiply the other reflections by it.
The remaining reflection acts by inversion on the translations.
If \(\xi^2\) is trivial on \(H\cap A\), those translations act
on \(V_\xi\) by scalars, and any remaining reflection has two
nondegenerate eigenlines. Thus \(H\) preserves a nonisotropic
line and the orientations agree on the tuple by
Lemma~\ref{lem:orientation}.

Conversely, take translations \(a_1,\ldots,a_r\) such that no
\(\xi^2\) is trivial on all of them. Denote their images by
\(g_i\) and put \(B=\bigoplus_\xi B_\xi\). The polynomial
\begin{equation}\label{eq:pf}
  \mathcal P_{\mathbf T}(x_1,\ldots,x_r)
    =\Pf\!\left(B\sum_{i=1}^r T_i(x_i-x_i^{-1})\right)
\end{equation}
is invariant under simultaneous \(\SO(V)\)-conjugation and
changes sign under orientation reversal. Its evaluation is
\begin{equation}\label{eq:pfprod}
 \mathcal P_{\mathbf T}(g_1,\ldots,g_r)
    =\pm\prod_\xi
        \left(\sum_i T_i(\xi(a_i)-\xi(a_i)^{-1})\right).
\end{equation}
All factors are nonzero linear forms. Avoiding their hyperplanes
gives one separating Pfaffian.

\paragraph{Order-four characters.}
Take \(A=(\Z/4)^r\). Lift each nonzero binary form on \(A/2A\)
to a row \(\lambda\) with entries zero or one, and add the row
\(e_1^*+2e_2^*\). Use \(\xi(a)=i^{\lambda(a)}\) with \(i^2=-1\).
The \(2^r\) rows include the coordinate forms and are pairwise
distinct up to sign. Fewer than \(r\) generators project into
a proper binary subspace, killed by a nonzero binary form.
The corresponding character has trivial square there. On the
standard translation basis take \(T_j=2^{j-1}\). Each binary
row contributes \(2i\) times a positive integer in
\eqref{eq:pfprod}, and the extra row contributes \(2i\).

\paragraph{Odd prime exponent.}
For \(A=\F_p^r\) take one form \(\lambda\) on each projective
line in \(A^\vee\) and use \(\xi(a)=\zeta_p^{\lambda(a)}\).
If the count is odd and \(p\ge5\), add a multiple of the
first form by a scalar other than \(0,\pm1\). If the count is
odd and \(p=3\), enlarge \(A\) by one coordinate, extending
the old forms by zero, and add the last coordinate form.
In all cases fewer than \(r\) translations project to a proper
subspace of the first \(r\) coordinates, annihilated by one
of the original forms. Use the first \(r\) standard translations
for separation, adding \(e_{r+1}\) to the first translation
in the enlarged case. Every row is nonzero on this tuple.

\paragraph{Optimality in this model.}
For any list of \(L\) character planes as above, suppose \(b>0\)
characters still have square trivial on all translations so
far selected. A uniform new translation leaves at most \(b/2\)
such characters on average, since each kernel has index at
least two. The identity leaves \(b\), so some choice leaves
strictly fewer than \(b/2\). If arity \(r\) is necessary,
\eqref{eq:pfprod} forces at least one survivor after \(r-1\)
choices. Reading the strict integer inequalities backwards gives
\(L\ge 1+2+\cdots+2^{r-1}=2^r-1\), hence \(L\ge2^r\) by parity.
For elementary abelian translations of odd exponent \(p\) the
average is \(b/p\), giving the second bound with \(p\) in place
of \(2\) and the same rounding to even.

\paragraph{Rigidity of the projective directions.}
In the odd exponent case the unrounded equality is the
Bose--Burton equality case \cite{BB}. More precisely, for
\(A=\F_p^n\) the distinct projective character directions
meet every codimension-\((r-1)\) projective subspace in the
dual. Indeed its annihilator has an \((r-1)\)-tuple of
generators, which must leave a character trivial. This forces
at least \((p^r-1)/(p-1)\) directions, and equality forces
all points of a projective \((r-1)\)-space.

For the last assertion, \(n\ge r\) since a basis separates.
Project from any missing point onto a hyperplane. Each
codimension-\((r-1)\) subspace of the hyperplane lifts to
one of the original projective space by adjoining the centre
of projection. Thus the image still has the meeting property.
Induct from \(n=r\), where all points are necessary. At
equality every such projection is injective on the set, so
no missing point lies on a line joining two of its members.
Closure under lines proves the assertion. This determines
the projective directions, leaving the choice of character
representatives and any extra plane required by parity separate.

\subsection{Realization, exhaustion and the whole tower}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Choose the curve characteristic prime to \(|G_0|\) and greater
than \(2L\). Over the algebraic closure of its prime field
take a smooth projective curve of genus at least \(r+2\).
The prime-to-characteristic surface presentation
\cite[Expos\'e~X]{SGA1} gives a connected \'etale \(G_0\)-cover:
send one member of each symplectic generator pair to the
identity and the other members to a generating list of \(G_0\).
The curve, the cover and its deck action descend to a common
finite field. The geometric fundamental group still surjects
onto \(G_0\), so the image on the arithmetic group of every
constant-field extension is the same.

Compose the quotient with the representation above and choose
an orientation reversal \(j\). The two parameters have finite
centralizer and finite image. They therefore have the zero
resonance space and each supplies exactly one simultaneous
cuspidal eigenline by the finite-centralizer case of Paper I
\cite[Corollary~6.8]{I}. For this application the split even
special orthogonal group has the same standard dual root datum.
We specify the hypotheses of that input. The standard trace
form is nondegenerate on the skew-adjoint matrices and on each
Levi centre since the characteristic exceeds \(2L\).
The general linear factors use characteristic coefficients.
For the even orthogonal factor the diagonal invariants under even
sign changes and permutations are generated by the symmetric
functions of the squares and the product of the coordinates.
Characteristic coefficients and the Pfaffian realize these
generators, and regular semisimple density gives injectivity.
The centralizer of a semisimple Lie element is a Levi by the
orthogonal decomposition into the zero space and pairs of
opposite eigenspaces. Finally for a nonzero nilpotent skew
endomorphism \(T\), the image of its highest nonzero power
is isotropic and killed by \(T\). Choose a rational line
there and continue on the perpendicular quotient until the
induced endomorphism vanishes. The resulting rational flag
puts \(T\) in the Lie algebra of the unipotent radical.
This works over every extension field. These are precisely the
group conditions used for the unramified comparison in Paper I.

The two parameters are distinct by the full centralizer
calculation. Every single argument has the same conjugacy class
on them by the short-tuple argument. Conversely, any competing
semisimple parameter with these local classes has the same
standard trace on the whole group by Chebotarev. Semisimplicity
and character independence identify its standard representation.
On each isotypic summand the two invariant symmetric forms are
related by a module automorphism: the multiplicity forms have
the same symmetry type and rank over the algebraically closed
coefficient field. Thus the competitor is orthogonally conjugate
to the given parameter. This orthogonal orbit consists of
exactly the two special orthogonal classes, so the ordinary
multiplicity is exactly two. This exhaustion need not assume a
finite image for the competitor.

Choose once and for all lifts of \(a_1,\ldots,a_r\) in the
geometric fundamental group. Their matrices are unchanged at
every constant-field level. The same is true of the full image
and the preceding exhaustion argument applies on each curve.
In the notation of Paper I \cite[Theorem~19.1]{I} one can take
\(N_\sigma=1\): adjust a degree-one lift by a geometric element
so that its finite image is trivial. The geometric centralizer Lie algebra is zero and first
cohomology with finite adjoint coefficients has weight one.
Equivalently the torus of Paper I \cite[Theorem~19.4]{I}
is trivial. Paper I \cite[Theorem~20.4]{I} gives persistence
also on any connected finite separable cover with unchanged
arithmetic image. The short-tuple conjugacies still hold and
one can lift the separating translations to arithmetic
arguments on the cover.

Normalize \eqref{eq:pf} by its first nonzero value, giving an
operator \(S_0\) with eigenvalues \(1,-1\). The determinant-minus
reflection on a split hyperbolic plane is defined over the
constant field. Its outer pullback \(R_0\) on bundle functions
preserves the level and the cuspidal kernels. Changing structure
group transports the modifications by the dual diagram
involution, commuting with coalescence, partial Frobenius,
creation and annihilation. Thus the labels are exchanged, as
in Paper I \cite[Theorem~11.5]{I}. In a basis
\(v,R_0v\) the operators are the diagonal sign and the swap.
The two projectors \((1\pm S_0)/2\) and their products with
\(R_0\) give the four matrix units. The excursion algebra alone
is diagonal on the pair.
\end{proof}

The sharp lower bound also holds when one restricts the tests
to based good Frobenius elements. For a fixed extension degree
choose distinct places with the \(r\) assigned translation images
by Chebotarev and choice of paths. These places may depend on the
degree. The geometric tuple above is common to the entire tower.

\begin{corollary}[Prescribing survival and separation together]
\label{cor:jointtower}
Fix a split connected reductive group \(G\) and an integer
\(r\ge2\). On one curve over a finite field, every survival
set \(\mathcal S\) of Paper I \cite[Theorem~1.3]{I} for
\(G\) is realized by a pair of finite-image labels for
\(G\times\SO_{2L}\), \(L=2^r\). The two labels have the
same ordinary classes. At degree \(n\) both occur if
\(n\in\mathcal S\), and neither occurs otherwise. Whenever
they occur, their minimum separating arity is \(r\), with
one common geometric tuple for all the sets and degrees.
Fixing the first simultaneous label and the second ordinary
type gives exactly these two lines in every surviving degree.
\end{corollary}

\begin{proof}
Choose the characteristic sufficiently large for both groups.
In the simultaneous construction of Paper I
\cite[Proposition~22.2]{I}, adjoin one further finite factor
to both the ambient group and the geometric deck group.
Use the generalized dihedral group of the binary construction
above, with Frobenius lift the identity on that factor.
The same complete intersection and descent give a common
curve with geometric monodromy onto the full product.
For each survival pattern use its parameter on \(G\) and
the two orientations on the additional factor.

These parameters have finite image. Their relative fixed
Lie algebras at every degree are direct sums, and the second
summand vanishes throughout the tower. Thus Paper I
\cite[Corollary~6.8]{I} gives the claimed multiplicities.
Exhaustion with the first label fixed follows from the
orthogonal exhaustion in Theorem~\ref{thm:sharp}. The
ordinary classes on the first factor alone could admit
other labels. With fewer than \(r\) arguments the conjugator
on the second factor and the identity on the first give
simultaneous conjugacy in the product. Lift the same \(r\)
translations to the geometric group and pull the Pfaffian
back from the second factor. It separates the pair in
every surviving degree.
\end{proof}

\subsection{Exact order on the two eigencharacters}

\begin{lemma}[Integral orientation difference]\label{lem:halfpf}
Work over \(\Z\) with the split quadratic lattice
\(q_0=\sum_{j=1}^L X_jY_j\), polar matrix \(B\) and smooth
split group \(\SO(q_0)\). For a matrix \(C\) of size \(2L\) put
\[
 H_L(C)=[t^L]\sqrt{\det(B+t(C+C^t))/\det B},
\]
using constant term one. Then \(H_L\) is an integral polynomial,
invariant under orthogonal congruence, and
\[
 Q(C)=\tfrac12\big(H_L(C)+\Pf(C-C^t)\big)
\]
is an integral special orthogonal invariant. Its difference
under a determinant-minus-one congruence is \(\Pf(C-C^t)\).
\end{lemma}

\begin{proof}
Use independent entries of \(C\). Write \(S=B+t(C+C^t)\)
and form the alternating matrix \(A\) whose strict upper
triangle agrees with that of \(S\). Choose \(P=\pm\Pf(A)\)
with \(P(0)=1\). Since the diagonal of \(S\) is even,
\(S=A+2D'\) with \(D'\) integral, zero strictly above the
diagonal and equal to \(-A\) strictly below it. Therefore
\[
 \det S\equiv\det A+2\tr(\operatorname{adj}(A)D')
          =(1-2L)\det A\pmod4 .
\]
Indeed the adjugate is skew, and each strict half of the sum
for \(\tr(\operatorname{adj}(A)A)=2L\det A\) contributes
\(L\det A\). As \(\det B=(-1)^L\equiv1-2L\bmod4\), we have
\(\det S/\det B=P^2(1+4Y)\) with
\(Y\in t\Z[C][[t]]\). The series \(\sqrt{1+4Y}\) is integral
and congruent to one modulo two, since its coefficient of
\(Y^n\) for \(n>0\) is
\(2(-1)^{n-1}\binom{2n-2}{n-1}/n\), twice a signed Catalan number.
Consequently \(H_L\equiv[t^L]P\equiv\Pf(C-C^t)\bmod2\).
This gives the integral polynomial \(Q\).
Uniqueness of the square root with constant term one in
characteristic zero gives orthogonal invariance of \(H_L\).
The Pfaffian transforms by the determinant. These identities
extend integrally by flatness of the split orthogonal group
and its special orthogonal subgroup.
\end{proof}

For \(C=B\sum_i T_i x_i\) simultaneous conjugation acts by
congruence, and \(\Pf(C-C^t)=\mathcal P_{\mathbf T}\).
Thus the coefficients of \(Q(C)\) are integral excursion
functions whose orientation differences are exactly the
coefficients of \eqref{eq:pf}. Taking the difference of the
uncorrected Pfaffian would introduce an extra factor of two.

\begin{theorem}\label{thm:pairorder}
In Theorem~\ref{thm:sharp} take any coefficient prime
\(\ell\) different from the curve characteristic and a
splitting valuation ring \(\OO\) containing the character values.
Put \(\delta=2\) in the order-four construction and
\(\delta=\zeta_p-1\) in the odd prime construction. The image
of \(\cB_{\OO}\) under the two eigencharacters is precisely
\eqref{eq:intropair}. The same image is obtained on the single
tuple of \(r\) geometric arguments at every level of the
constant-field tower.
\end{theorem}

\begin{proof}
Fix a tuple of any length \(a\) in the finite image. For each
argument fix its reflection bit \(\epsilon_i\in\{0,1\}\).
Restrict an integral simultaneous invariant to the matrices
\[
 x_i=\left(\bigoplus_{j=1}^L
       \operatorname{diag}(z_{ji},z_{ji}^{-1})\right)s^{\epsilon_i},
 \qquad 1\le i\le a .
\]
This gives a Laurent polynomial over \(\OO\) in independent
variables. Swapping the two vectors of plane \(j\) inverts
that entire row of variables and commutes with \(s\). Thus
coefficients are constant on the orbits of even sets of row
inversions. One odd inversion gives the opposite orientation.

Write a monomial as \(\prod_j m_j\) with \(m_j\) from row \(j\).
If some \(m_j=1\), the even orbit sum is fixed by an odd
inversion. Otherwise every row inversion acts freely on its
two choices, and the even orbit sum minus its odd partner is
\[
                         \prod_{j=1}^L(m_j-m_j^{-1})
\]
up to sign. On the given tuple each \(m_j\) is a fourth root
of unity or a \(p\)-th root, respectively. Every factor belongs
to \(\delta\OO\). This proves the inclusion in
\eqref{eq:intropair} for all generators without dividing an
orbit sum by its size.

On the separating tuple every linear factor in \eqref{eq:pfprod}
divided by \(\delta\) is integral and primitive. In the first
construction some coefficient after division is \(\pm i\).
In the second, for \(\ell=p\) the reductions are
\(2\lambda(a_i)\), not all zero. For \(\ell\ne p\) the
root retains order \(p\). Products of primitive polynomials
over a valuation ring are primitive by reduction to the residue
field. By Lemma~\ref{lem:halfpf} some coefficient of \(Q(C)\)
therefore has values whose difference \(c\) generates
\(\delta^L\OO\). Together with constants this gives the entire
order.
\end{proof}

\begin{corollary}[Depth and arity]\label{cor:precision}
Put \(h_0=L v_\varpi(\delta)\). The reduced eigencharacters
are equal through depth \(h_0\). At every depth \(m>h_0\)
they have minimum separating arity \(r\). The least
\(\varpi\)-exponent clearing a primitive coordinate projector in
the two-character image is \(h_0\).
\end{corollary}

\begin{proof}
Equality through the indicated depth and the projector assertion
follow by taking coordinate differences in \eqref{eq:intropair}.
The coefficient attaining the ideal has values with
difference of valuation \(h_0\), whereas every shorter tuple is
simultaneously conjugate already in characteristic zero.
\end{proof}

When \(\delta\) is a nonunit the abstract reduction records
a nilpotent. Indeed with \(c\) as in the proof, the order has
basis \(1=(1,1)\), \(z=(0,c)\) and relation \(z^2=cz\).
Its reduction as an algebra is the algebra of dual numbers, while
the two reduced characters coincide. The preceding calculation
concerns the image on the two characters. The action on a
particular integral lattice additionally uses the lattice
inclusion of Section~\ref{sec:order}.

\subsection{Logarithmic growth with orthogonal rank}\label{sec:logrank}

Let \(a_L\) be the supremum of the minimum separating arity of
pairs of distinct hyperspecial cuspidal labels for split
\(\SO_{2L}\), allowing the curve and finite field to vary.

Weidner \cite[Proposition~21]{Weidner} gives the bound \(L\)
for element-conjugate semisimple homomorphisms via the polarized
Pfaffian. Our estimate below improves its growth for large \(L\).
The sharp value at each fixed \(L\) remains a separate question.

\begin{theorem}[Orthogonal rank bounds]\label{thm:logrank}
For \(L\ge5\),
\[
   1+\lfloor\log_2(L-1)\rfloor
          \ \le\ a_L\ \le\
         \min\{L,\lfloor\log_2(L(2L+1))\rfloor\}.
\]
The lower bound holds for pairs of ordinary multiplicity two
remaining distinct and cuspidal throughout the constant-field
tower. The upper bound holds for arbitrary semisimple
orthogonal parameters of dimension \(2L\) with determinant one.
\end{theorem}

\begin{proof}
\emph{Halving the excess commutant.}
Suppose two parameters agree at arity one. Their standard
characters agree, so the two semisimple representations are
isometric by the multiplicity-form argument above. If the
labels are distinct, they differ by an orientation reversal.
Let \(H\) be the reductive closure of the first image.
Its orthogonal centralizer contains no element of determinant
minus one. On \(V=k^{2L}\) let \(E\) be the self-adjoint
endomorphisms. Choose an \(H\)-stable complement \(B\) to
\(E^H\), of dimension \(m\le L(2L+1)-1\), since the identity
is fixed.

Pass to complex coefficients and take a Zariski dense compact
subgroup \(K\subset H\) by the unitary trick
\cite[Theorem~2.4]{Ber}. To apply Weidner's bound, restrict
the two orientations to \(K\). Equality of single-argument
class functions extends by density and implies elementwise
conjugacy there, since compact elements are semisimple.
Global conjugacy on \(K\) would extend to \(H\).
Thus the polarized Pfaffian separates on an \(L\)-tuple.
Its nonvanishing extends to a nonempty open subset of \(H^L\),
which meets the original dense image tuples.

For the logarithmic bound give \(B\) a \(K\)-invariant Hermitian
metric. For any nonzero subspace \(U\subset B\) of dimension
\(b\), the real trace on \(U\) of the compression of \(k\in K\)
has average zero, since \(B^K=0\). It is positive near the
identity, so it is negative somewhere. In an orthonormal basis
of \(U\) starting with a basis of \(U\cap B^k\), its value is
at least \(2\dim(U\cap B^k)-b\). Thus some \(k\) leaves
strictly fewer than \(b/2\) dimensions. Iterating on the common
fixed subspace reaches zero in at most
\(\lfloor\log_2(m+1)\rfloor\) steps: if \(r\) steps are used,
backwards induction gives \(m\ge 2^r-1\).

The chosen tuple has exactly \(E^H\) as its self-adjoint
commutant. If a determinant-minus isometry commuted with
the tuple, its generalized \(-1\)-eigenspace would be
nondegenerate and odd-dimensional, since all other eigenvalues
outside \(\{1,-1\}\) occur in reciprocal pairs. Its orthogonal
projector would lie in \(E^H\), so negation on that subspace
would centralize all of \(H\), a contradiction. The tuple
generates a group with reductive closure by compactness, so
the two orientations have distinct closed orbits. A separating
invariant remains separating on a nonempty open subset of
\(H^r\), which meets the original dense image tuples. This
proves the upper bound. Pairs already separated at arity one
satisfy it as well.

\emph{Two missing directions per plane.}
Put \(r=1+\lfloor\log_2(L-1)\rfloor\) and \(A=\F_2^r\).
We need a simple graph with vertex set \(A^\vee\setminus\{0\}\),
no isolated vertices, \(L\) edges and
\[
                        \sum_{\{u,v\}}(u+v)=0.
\]
Start with the triangle on \(u,v,u+v\) for any two distinct
vertices, and a matching on the remaining \(2^r-4\) vertices.
The sum is zero since both the sum of all vertices and the
sum of the triangle vertices are zero. There are \(2^{r-1}+1\)
edges. Replace any number of matching edges by paths of length
two through the same triangle vertex. Each replacement adds
one edge and preserves the sum. After all replacements one
can also replace the opposite triangle edge by a path through
one vertex outside the triangle. No repeated edge is created,
and every count through \(2^r\) is obtained.

In each edge plane use the dihedral group of order eight
generated by two reflections \(s,t\) whose product has order
four. Label its abelianization by the two reflection bits.
For a basis of \(A\) choose lifts of the bit pairs
\((u(a),v(a))\) independently on each edge. Let \(H_0\)
be the subgroup of the product generated by those \(r\)
lifts. Its image in the product of abelianizations identifies
with \(A\), since the vertices span. The graph sum gives
determinant one. Each plane is simple: the two independent
bits give both reflection classes and generate the dihedral
group. Two edge modules are inequivalent, since the elements
squaring to minus identity on a plane project precisely to
\(\{a:u(a)=v(a)=1\}\). The only linear forms identically one
on this affine subspace are \(u,v\), recovering the edge.

For fewer than \(r\) arguments some vertex vanishes on all
their images in \(A\). On any incident plane the projected
subgroup therefore lies in the inverse image of a coordinate
axis. This group consists of signs and one reflection up to
sign and preserves a nonisotropic line. The full image has
only even-dimensional pairwise inequivalent orthogonal simples.
Thus Lemma~\ref{lem:orientation} gives exact arity \(r\).
Realize \(H_0\) as a geometric quotient by the same surface
presentation and descent as in Theorem~\ref{thm:sharp}, in
characteristic greater than \(2L\). The same occurrence and
exhaustion proof gives exactly the two cusp lines throughout
the tower.
\end{proof}

For instance arity three is attained in \(\SO_{10}\).
The smaller dimension here is possible because the reflections
can vary from one plane to another. The optimality assertion
of Theorem~\ref{thm:sharp} assumes a common inversion.

\section{Sharp arity over a curve and its constant extensions}\label{sec:allgenus}

Two simultaneous labels will be called distinct throughout
the tower if their restricted parameters are nonconjugate over
every finite extension of the constant field. The upper bound
below only requires this distinction. In the examples giving
equality both labels also remain cuspidal throughout the tower.

\begin{theorem}[Two sharp genus bounds]\label{thm:allgenus}
Let the split connected reductive group and the field of
constants vary, at everywhere hyperspecial level.
For every \(g\ge1\) the largest minimum number of simultaneous
arguments separating two cuspidal labels is \(2g+1\).
For labels distinct throughout the tower, it is \(2g\).
In both assertions one can take an ordinary spherical type of
multiplicity exactly two. In genus one the first maximum is
attained for a dual group that is a central quotient of
\(\SL_2^8\).
\end{theorem}

\subsection{The geometric generators and the connected centre}

By lifting and specialization \cite[Expos\'e~X]{SGA1} the
geometric fundamental group is topologically generated by
\(2g\) elements. Adjoin a degree-one lift. If two characters
agree on every simultaneous invariant on this tuple, they
agree on all tuples of words in its entries by substitution
of words. Continuity and density then give equality on all
tuples. This argument uses no finiteness of the image.

The tower assertion needs a further argument. For infinite
images, equality on the geometric group alone need not eliminate
an infinite-order constant twist.

\begin{lemma}\label{lem:joint}
Suppose the geometric group is topologically generated by
\(r\ge1\) elements. If two semisimple parameters agree on
all invariant tests of arity \(r\), they become conjugate over
a finite constant extension.
\end{lemma}

\begin{proof}
Take the joint Zariski closure \(H\subset D\times D\) and
let \(K\lhd H\) be the geometric closure. The group \(H\)
is reductive since its unipotent radical projects trivially
to both reductive images. Then \(K^\circ\) is reductive by
normality. The quotient \(H/K\) is commutative by density of
the cyclic degree image. In particular
\[
  [H^\circ,H^\circ]\subset K^\circ,\qquad
  K H^\circ=KT,\qquad T=Z(H^\circ)^\circ.
\]
Write \(x_1,\ldots,x_r\) for the joint images of geometric
generators. They generate a Zariski dense subgroup of \(K\).
Conjugation on \(T\) by the possibly disconnected \(K\)
requires care: a component can invert a central torus of
\(H^\circ\). We need only the part mapping onto the quotient.
Indeed \(K\) acts trivially on \(T/(T\cap K)\). On rational
cocharacters average over the finite action of \(K/K^\circ\).
It follows that \(T_0=(T^K)^\circ\) surjects onto that torus
quotient. Thus \(KT_0=KH^\circ\) and \(T_0\) centralizes \(K\).

Choose \(t\in T_0\) such that the cyclic closure of \(x_1t\)
contains \(T_0\). To see this in a faithful matrix representation,
simultaneously diagonalize \(T_0\) and the semisimple part of
\(x_1\). Choose the coordinates of \(t\) in a torus basis
multiplicatively independent modulo the subgroup generated by
the eigenvalues of \(x_1\). This is possible by avoiding
countably many relations over the uncountable coefficient
field. Every diagonal character trivial on \((x_1)_{\rm ss}t\)
is then trivial on \(T_0\). The cyclic closure contains the
semisimple part by Jordan decomposition and therefore all
of \(T_0\). Hence \(x_1t,x_2,\ldots,x_r\) generate a Zariski
dense subgroup of \(KH^\circ\).

Agreement on \(r\)-tuples extends to \(H^r\) by density.
Apply it to this generating tuple. Its two projections have
closed simultaneous orbits since their generated closures are
reductive. Equality of invariant functions therefore gives
one conjugation on the tuple, hence on \(KH^\circ\).
A power of a degree-one lift belongs to \(H^\circ\), so
this conjugation works over a finite constant extension.
\end{proof}

\subsection{A pair distinguished by the trace of a central twist}

\begin{proposition}\label{prop:binary}
For \(r\ge3\) put \(A=\F_2^r\). There is a split semisimple
dual group of rank
\[
                     2(r+1)\lceil(r-1)/2\rceil
\]
and two homomorphisms from \(A\) with finite centralizer
which are conjugate on every proper subspace and are not
conjugate on \(A\). They exhaust the conjugacy classes with
their individual element classes, even among semisimple
parameters on any group surjecting onto \(A\).
\end{proposition}

\begin{proof}
Use the \(r+1\) vectors \(u=e_1,\ldots,e_r,\sum_i e_i\).
For each \(u\) choose pairs of independent forms spanning
\(u^\perp\subset A^\vee\) collectively, using
\(\lceil(r-1)/2\rceil\) pairs. Pair off a basis and, if one
form remains, pair it with the first. Each pair gives a
surjection \(p:A\to\F_2^2\). Use two copies of each pair.
In the product \(\widetilde D\) of the corresponding copies
of \(\SL_2\), identify the centre with a binary vector space
and map each coordinate vector to its associated \(u\).
Let \(D\) be the quotient by the kernel of this map. Its
centre is \(A\), and its adjoint quotient is the product of
the corresponding \(\mathrm{PGL}_2\)'s.

Use the Klein four group in \(\mathrm{PGL}_2\) lifted by the
quaternion group in \(\SL_2\). In a coordinate take a
set-theoretic quaternion lift of \(p(a)\), using the same
lift in both copies. Every multiplication error is a pair
of equal signs, trivial in the quotient by construction.
This gives a homomorphism \(s:A\to D\). Each projective
coordinate is onto the Klein four group, which is its own
centralizer in \(\mathrm{PGL}_2\): in a basis diagonalizing
one involution, commuting also with a swap leaves just
these four projective matrices. In particular \(s\) has finite
centralizer.

The central twists are \(s_f(a)=f(a)s(a)\) for
\(f\in\End_{\F_2}(A)\), writing a central element multiplicatively
in this formula. Any conjugation between twists projects
coordinatewise into the Klein four centralizer. The commutator
on the quaternion lifts is the nondegenerate alternating form
on \(\F_2^2\). Thus conjugations in a given coordinate add to
\(f\) exactly the maps \(u\otimes\ell\) for \(\ell\) in the
span of its two forms. Altogether they add
\[
   \sum_u u\otimes u^\perp
        =\ker\big(\tr:\End_{\F_2}(A)\to\F_2\big).
\]
Indeed the annihilator of the sum under the perfect trace
pairing consists of matrices preserving each of the listed
lines. The coordinate lines force diagonality and the last
line forces scalarity. This argument also works for even \(r\).
There are precisely two twist classes. On a proper subspace
the trace of a twist can be changed without changing its
restriction: add \(v\otimes\ell\) with \(\ell\) zero on the
subspace and \(\ell(v)=1\). This proves conjugacy there.

For exhaustion, any semisimple competitor on the source
group has the same character in a faithful representation.
Semisimplicity forces it to factor through \(A\). Each
projective coordinate has the specified kernel and a Klein
four image. All ordered realizations of that quotient are
conjugate: diagonalize the first involution, then use a
diagonal conjugation to normalize the second, which exchanges
the eigenlines. These coordinate conjugations lift to \(D\)
over \(k\). The competitor now differs by a central homomorphism,
already counted above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allgenus}]
Lemma~\ref{lem:joint} gives the second upper bound with \(r=2g\).
Choose a curve of genus \(g\) in odd characteristic, extending
constants so that its geometric mod-two homology is constant.
Using a degree-one lift, the arithmetic group surjects onto
\(\F_2^{2g}\oplus\F_2\), the last coordinate being degree
modulo two. Apply Proposition~\ref{prop:binary} with \(r=2g+1\).
Every shorter tuple spans a proper subspace. A basis separates
because the two orbits are closed and distinct. The same
holds over odd extensions, while over even extensions the
two homomorphisms become conjugate.

Here the split group dual to \(D\) is centrally isogenous to
a product of \(\SL_2\)'s by an isogeny of degree a power of
two. The hypotheses of Paper I hold in odd characteristic.
Indeed the central isogeny identifies the Lie algebras and
parabolics. In each factor the trace pairing is nondegenerate
also on a Cartan, and the quadratic invariant gives Chevalley
restriction. The centralizer of a nonzero semisimple Lie
element is its torus, scheme-theoretically by diagonalization
and the \'etale central isogeny. A nonzero nilpotent determines
a rational kernel line over every extension. Products give
all four assertions. Finite image and finite centralizer
therefore supply one line per label by \cite[Corollary~6.8]{I}.
Chebotarev and Proposition~\ref{prop:binary} give exhaustion
of the ordinary type.

For the second lower bound omit the degree coordinate and
take \(r=2g\) when \(g\ge2\). The geometric quotient is already
surjective and stays so over every extension. For \(g=1\)
use Paper I \cite[Corollary~11.8]{I} with \(n=3\).
Its two lines are distinguished by a commutator on a fixed
geometric pair at every degree.
\end{proof}

For genus zero the arithmetic group is procyclic, so a single
argument suffices. For example a split torus with degree taken
modulo two has two distinct unramified characters, which agree
after quadratic extension.

\subsection{Sharpness within even orthogonal groups}\label{sec:genusarity}
The binary construction proves the general genus bound.
For \(g\ge2\) the arithmetic argument can be made essential
within a single simple dual type.

\begin{theorem}[Orthogonal realization of the genus bound]\label{thm:genusarity}
For each \(g\ge2\) the largest minimum arity separating two
distinct simultaneous cuspidal labels on a curve of genus \(g\)
is \(2g+1\). It is attained on an ordinary type of multiplicity
two for the split group
\[
                        \SO_{\,2^{2g+1}+4}.
\]
The two labels agree on every tuple of geometric arguments,
of arbitrary length. They retain exact arity \(2g+1\) over
every odd constant-field extension.
\end{theorem}

\begin{proof}
\emph{A curve with an involution.}
Put \(r=2g\) and work first over an algebraic closure of a
finite field of characteristic greater than \(2^{r+1}+4\).
Choose a smooth hyperelliptic curve of genus \(g\), a Weierstrass
base point and the hyperelliptic involution \(j\). Write
\(\Gamma\) for the geometric fundamental group. On the Jacobian
\(j\) acts by inversion, since a point and its image sum to
twice the base point in divisor class. Hence it acts by
negation on the prime-to-characteristic abelian quotients,
in particular on
\[
                 A=\Gamma^{\rm ab}/4=(\Z/4)^r
                 \quad\text{and on a quotient } C_3 .
\]
Let \(K\) be the kernel of this last quotient. It is the
fundamental group of a cyclic \'etale cover \(Y\) of genus
\(3(g-1)+1\). The action of \(j\) on \(K\) has order dividing
two and inverts the deck action on its character space.

\emph{A free orbit of quadratic characters.}
The \(\F_2\)-space \(H=\Hom_{\rm cont}(K,\F_2)\) has dimension
\(6(g-1)+2\). Its deck invariants have dimension \(2g\) by
restriction and transfer, since three is odd. Let \(U\) be
the kernel of the deck norm on \(H\), of dimension \(4(g-1)\).
Every nonzero member of \(U\) has deck orbit of size three.
Each reflection in \(C_3\rtimes\langle j\rangle\) fixes a
subspace of \(U\) of dimension \(2(g-1)\). Indeed after
extending scalars it interchanges the nontrivial deck
eigenspaces in inverse pairs, with fixed space the graph of
an isomorphism on each pair. This works in characteristic two.
The fixed spaces of two distinct
reflections intersect only at zero, since their product
generates the deck group. Thus for \(b=2^{2(g-1)}\) there are
\[
                 b^2-1-3(b-1)=(b-1)(b-2)\ge6
\]
vectors in free dihedral orbits. Choose one such character
\(\eta\), writing its values as signs.

\emph{An orthogonal representation.}
Work in \(\Gamma\rtimes\langle j\rangle\). Use just the
\(2^r-1\) order-four planes indexed by nonzero binary rows
above, omitting the extra row. On them \(j\) exchanges each
pair of lines, with total determinant \(-1\). Add the
six-dimensional module
\[
                W_\eta=\operatorname{Ind}_{K}^{
                        \Gamma\rtimes\langle j\rangle}\eta .
\]
This is a signed permutation module with the standard symmetric
form. The six distinct \(K\)-characters are transitively permuted,
so the module is simple. Its restriction to \(\Gamma\) is the
orthogonal sum of two three-dimensional modules exchanged by
\(j\). Their determinant characters on \(\Gamma\) are related
by \(j\), hence equal since \(j\) inverts the abelianization.
Thus \(\det W_\eta\) is trivial on \(\Gamma\), while \(j\)
has determinant \((-1)^3\) by exchanging the two summands.
This cancels the determinant of the planes. The resulting
representation has dimension \(2(2^r-1)+6\) and is a
multiplicity-free sum of even-dimensional orthogonal simples.
Its centralizer consists of independent signs, all of determinant
one.

\emph{Arithmetic realization.}
The action just constructed factors through the finite quotient
on the geometric side obtained by intersecting the kernel of
\(\Gamma\to A\) with the kernel of \(K\to K^{\rm ab}/2\).
This intersection is normal and \(j\)-stable. Descend the
pointed curve and involution to a finite field, then extend
the constants so that pointed Frobenius fixes the quotient
map. This is possible by finite \'etale descent, or by the
continuous action on the finite set of maps to a fixed finite
group. Take the quadratic twist of the pointed curve by \(j\).
Its degree-one Frobenius now acts on the quotient by \(j\).
Sending it to \(j\) therefore realizes the full representation
on the arithmetic fundamental group. The image is unchanged
over odd extensions.

\emph{Why every shorter tuple fails.}
If all arguments have even degree, the two three-dimensional
summands in \(W_\eta\) are preserved. Negation on one
of them centralizes the tuple and reverses orientation.
Otherwise a tuple of at most \(r\) arguments projects to a
tuple containing a reflection in \(A\rtimes\langle j\rangle\).
Its translation subgroup is generated by at most \(r-1\)
translations. Some binary form vanishes on their reductions,
so the associated plane has a common nonisotropic invariant
line as before. Again the centralizer reverses orientation.
The full image has no such centralizer. A generating tuple of
length \(r+1\) therefore separates by Lemma~\ref{lem:orientation}.

Finally the finite-centralizer calculation of Paper I
\cite[Corollary~6.8]{I} and the
ordinary exhaustion argument in Theorem~\ref{thm:sharp} apply
verbatim in the indicated characteristic. Each orientation
supplies a cusp, and they exhaust their common ordinary type.
Over an even extension the orientations become conjugate by
the odd-dimensional summand argument. In fact the order-four
planes split into inverse pairs there, so their centralizer
contains a torus, while finite image leaves zero resonance.
The same corollary gives zero cuspidal multiplicity.
\end{proof}

\section{Integral commutators for the genus-one type}\label{sec:commorder}

Paper I \cite[Theorem~11.7 and Corollary~11.8]{I} constructs
an ordinary hyperspecial type of split \(\SL_n\) on an elliptic
curve in characteristic greater than \(n\), after making the
\(n\)-torsion rational. Its \(\varphi(n)\) cuspidal lines
have distinct global labels in the dual \(\mathrm{PGL}_n\)
and the same local classes at every place. Their Arthur factors
are trivial by Paper I \cite[Corollary~11.6]{I}. The primitive
\(n\)-th roots of unity index these labels. We calculate the
image of the integral order of Section~\ref{sec:order} on this
whole set. Use a splitting \(\OO\) containing \(\mu_n\) and
write \(Z\) for the function \(\zeta\mapsto\zeta\) on the index set.

\begin{theorem}[Integral commutator order]\label{thm:commorder}
The simultaneous image of \(\cB_{\OO}\) on the eigencharacters is
\[
  \boxed{\qquad
       \sum_{d=0}^{n-1}\frac{n}{\gcd(n,d)}\,\OO\,Z^d
       \ \subset\ \prod_{\operatorname{ord}(\zeta)=n}\OO .
       \qquad}
\]
This is a sum of modules, allowing relations among the powers.
One ordered pair of geometric arguments generates the order at
all levels of the constant-field tower.
\end{theorem}

\begin{proof}
Use the quotient \(A=(\Z/n)^2\) of the geometric fundamental
group from multiplication by \(n\), extended to the arithmetic
group. In a cyclic basis \(e_j\), \(j\in\Z/n\), choose lifts
of the ordered generators acting by
\(D_\zeta e_j=\zeta^j e_j\) and \(P e_j=e_{j+1}\).
Their commutator is \(\zeta I_n\). Thus every argument on
every label has a lift \(D_\zeta^{b_i}P^{a_i}\), with the
exponents independent of the label.

\emph{All arities.}
Pull an integral simultaneous invariant on \(\mathrm{PGL}_n\)
tuples back to general linear matrices. Restrict its \(i\)-th
argument to \(\operatorname{diag}(x_{ij})_j P^{a_i}\).
The resulting Laurent polynomial is invariant under scaling
each row independently and under cyclic translation of all
column indices at once, by conjugation by \(P\).
Every occurring exponent array \(m=(m_{ij})\) has row sums
zero. Group the monomials into cyclic orbit sums without
dividing by the stabilizer order.

On substituting \(x_{ij}=\zeta^{j b_i}\), each term in an
orbit has the same value \(Z^d\), where
\(d=\sum_{i,j}j b_i m_{ij}\bmod n\). If the orbit size is
\(t\mid n\), the rows repeat a block of length \(t\), and each
block has sum zero. Writing \(j=u+vt\) shows that the terms
in \(vt\) cancel and
\[
               d\equiv\frac nt\sum_i\sum_{u=0}^{t-1}
                           u b_i m_{iu}\pmod n .
\]
Thus \(n/\gcd(n,d)\) divides \(t\). This proves the upper
bound, since products of tests are tests on concatenated tuples.

\emph{One pair.}
Write \(a=v_\ell(n)\). For \(1\le d<n\) let
\(j=\ell^{\min(a,v_\ell(d))}\). The integral invariant
\[
    (x,y)\longmapsto
     \tr\!\left(\bigwedge\nolimits^j
        \big([\widetilde x,\widetilde y]^{d/j}\big)\right)
\]
is independent of the general linear lifts and descends
integrally along the scalar torsors. On the fixed pair it gives
\(\binom nj Z^d\). Now
\(\binom nj=(n/j)\binom{n-1}{j-1}\), with the last factor an
\(\ell\)-unit: for \(1\le h<j\) one has
\(v_\ell(n-h)=v_\ell(h)\). This attains the claimed coefficient
ideal. The constant term needs only the unit. The same geometric
lifts work at every degree.
\end{proof}

\begin{corollary}[Pairwise separation depth]\label{cor:commdepth}
Take distinct labels \(\zeta,\zeta'\) and normalize the valuation
by \(v_\ell(\ell)=1\). If \(\zeta/\zeta'\) has order divisible
by a prime other than \(\ell\), the difference ideal is the unit
ideal. If it has order \(\ell^b\), the difference ideal has valuation
\[
                  v_\ell(n)-b+1+\frac1{\ell-1}.
\]
Thus in the second case the first separating depth is one plus
this number multiplied by \(v_\varpi(\ell)\). Whenever separation
is possible, two arguments suffice and one never does.
\end{corollary}

\begin{proof}
In the first case use \(d=\ell^{v_\ell(n)}\).
In the second, only \(d\) with \(j=v_\ell(d)<b\) contribute.
The valuation of the corresponding generator difference is
\[
 v_\ell(n)-j+\frac1{\ell^{b-j-1}(\ell-1)} .
\]
Indeed all primitive \(\ell^{b-j}\)-th roots have the same
distance from one and the cyclotomic polynomial takes value
\(\ell\) at one. The minimum occurs at \(j=b-1\).
Single arguments are conjugate on all labels by the spectral
calculation of Paper I \cite[Theorem~11.7]{I}.
\end{proof}

\subsection{Colength and individual projectors}

\begin{theorem}\label{thm:colength}
Write \(n=m\ell^a\) with \(\ell\nmid m\), and
\(e=v_\varpi(\ell)\). If \(a=0\) the image of
Theorem~\ref{thm:commorder} is the full product. Otherwise put
\(h=\ell^{a-1}\), \(N=(\ell-1)h\). Its colength in the
full product is
\[
           \frac{3e}{2}\,\varphi(m)(aN-h).
\]
For \(N>1\) the least power of \(\varpi\) clearing a single
coordinate projector in the order is
\[
                      e\left(2a-\frac1{\ell-1}\right).
\]
For \(N=1\) every projector is integral.
\end{theorem}

\begin{proof}
The powers of \(Z^{\ell^a}\) have unit coefficients in the
order and separate the primitive \(m\)-th roots even after
reduction. Interpolation splits off their \(\varphi(m)\)
idempotents integrally. On each component write \(Z\) as
a constant unit times \(Y\), the variable primitive
\(\ell^a\)-th root. This gives the full product if \(a=0\).
Otherwise a basis of the order on this component is
\[
       \ell^{w_j}Y^j,\qquad
       w_j=a-\min(a,v_\ell(j)),\qquad 0\le j<N,
\]
with \(w_0=0\). Indeed the powers modulo \(\ell^a\) give the
original generating list up to units. To remove an exponent
\(N+u\), \(0\le u<h\), multiply
\(\Phi_{\ell^a}(Y)=\sum_{b=0}^{\ell-1}Y^{bh}=0\) by \(Y^u\).
All exponents have the same weight for \(u>0\). For \(u=0\)
the exponent zero has smaller weight and the others have
equal weight. Independence follows from the Vandermonde matrix.

The sum of the weights is
\(aN-\sum_{b=1}^a\lceil N/\ell^b\rceil=aN-h\).
At a primitive root \(\xi\), differentiating the cyclotomic
quotient gives
\[
 v_\ell(\Phi'_{\ell^a}(\xi))
          =a-v_\ell(\xi^h-1)=a-\frac1{\ell-1}.
\]
Thus the unweighted evaluation determinant has valuation
\((aN-h)/2\), by squaring the Vandermonde determinant.
Adding the weight contribution and summing over components
gives the colength.

For a coordinate projector the interpolation polynomial is
\(\Phi_{\ell^a}(Y)/((Y-\xi)\Phi'_{\ell^a}(\xi))\).
Before dividing by the derivative its coefficient of \(Y^j\)
is
\[
             -\xi^{-j-1}\sum_{b=0}^{\lfloor j/h\rfloor}\xi^{bh}.
\]
This is a unit since the number of terms is between one and
\(\ell-1\). Hence the derivative cost and the largest basis
weight add. For \(N>1\) the latter is \(a\), attained at
\(j=1\). For \(N=1\) both costs vanish.
\end{proof}

The order determines the pairwise depths and the costs of
the individual character projectors. For the actual integral
cusp lattice one must also compute its intersections with the
rational eigenspaces, as in Section~\ref{sec:lattices}.

\appendix
\contentsgroup{Moving coefficients beyond the unit}
\section{Finite orbit thickenings on moving tests}\label{sec:movingappendix}
Section~\ref{sec:deg} studies the action on the unit. Here we
keep the moving legs open. We first treat one closed orbit
for a finite list of tests. To pass to all arguments and all
tests at once, Theorem~\ref{cor:alltests} assumes the character
description also on those tests.

For moving coefficients we work with the regular representation
and closed orbits in finite tuple varieties. Our filtration is
constructed on this module, before taking its invariant tests.
The layers are representations of \(Z_D(\sigma)\). An Arthur
factor commutes with the pure part of an enhancement, whereas
its diagonal enters \(\sigma\) itself. These are different
centralizer conditions. Identifying this module with a coherent
sheaf on a parameter stack would require a further comparison.
For the local coherent-sheaf conjectures see \cite{Zhu}.

\subsection{Depth at a closed orbit}
Fix a finite list \(\mathcal V\) of diagonal \(D\)-representations,
including \(\bone\). For the tuple in \eqref{eq:regular}, let
\(E_0\subset\cA\) be the sum of the entire isotypic components
for the simple types occurring in their duals. It is finite
dimensional since the spaces \(H(V)\) are. Then \(M_0=R E_0\)
is a finite module over \(R\), and
\((M_0\otimes V)^D=H(V)\) for every test in the list.

Let \(x\in D^a\) have closed orbit \(O=D/S\). Denote its orbit
ideal by \(I\) and its quotient maximal ideal in \(B=R^D\)
by \(\fm\). Define finite-dimensional \(S\)-modules
\[
                   L_j=k_x\otimes_{R/I}(I^jM_0/I^{j+1}M_0).
\]
Write \(H(V)_\fm\) for the generalized space of the quotient
character.

\begin{theorem}[Finite depth]\label{thm:depth}
For a common finite \(l\) the quotient map induces
\begin{align}
 H(V)_\fm &\simeq ((M_0/I^lM_0)\otimes V)^D,\label{eq:jet}\\
 \gr H(V)_\fm &\simeq
          \bigoplus_{0\le j<l}(L_j\otimes V|_S)^S .\label{eq:layers}
\end{align}
The first isomorphism retains the \(B\)-action and the universal
matrices at the selected arguments on each moving test.
On the graded pieces these matrices are evaluated at \(x\).
For a commuting ordinary idempotent \(e\) on the regular
coefficient preserving this data,
\[
   \dim eH(V)_\fm=\sum_{j<l}\dim\Hom_S(V^\vee|_S,eL_j).
\]
\end{theorem}

\begin{proof}
Put \(F_j(V)=(I^jM_0\otimes V)^D\) and use the Rees algebra
\(\cR=\bigoplus_{j\ge0} I^j t^j\).
It is finitely generated, hence so is \(\cR^D\) by reductivity.
The module \((\cR\otimes E_0\otimes V)^D\) is finite over
\(\cR^D\), by applying finite generation to the square-zero
extension by the module before invariants. Choose homogeneous
generators. Let \(h_0\ge1\) bound the positive algebra generator
degrees and \(c\) the module generator degrees across all tests.
Exactness of invariants on the multiplication surjections
\(I^j\otimes E_0\to I^jM_0\) gives
\begin{equation}\label{eq:rees}
  \fm^j H(V)\subset F_j(V)\subset
                \fm^{\max(0,\lceil(j-c)/h_0\rceil)}H(V).
\end{equation}
Indeed \(\fm\subset I\). In the other direction, forgetting
\(t\) sends every positive-degree invariant generator into
\(\fm\). The degree count gives the stated number of factors.

Take \(n_0=\max(1,\max_{V\in\mathcal V}\dim H(V))\) and
\(l=c+h_0n_0\). On the \(\fm\)-primary summand the ideal
\(\fm^{n_0}\) acts by zero, by the strictly descending powers
until zero. On every other primary summand \(\fm\) contains an
element acting invertibly. Both extremes in \eqref{eq:rees}
at \(l\) are therefore exactly the sum of the other summands.
Exactness of invariants proves \eqref{eq:jet}, also when the
test has no \(\fm\)-part.

Each equivariant coherent quotient \(I^jM_0/I^{j+1}M_0\)
is a sheaf on \(D/S\). Its pullback to \(D\) is trivialized
by the action, with descent given by the \(S\)-action on its
fibre. Invariant sections correspond to invariant fibre vectors
by \(v\mapsto(gx\mapsto gv)\). This yields \eqref{eq:layers}
and the dimension formula. The selected matrices act by
multiplication on the module factor with matrix entries on
the representation factors. They preserve the filtration and
reduce to the matrices at \(x\) on each layer.
\end{proof}

All \(F_j(V)\) through this depth can be read from finitely many
covariants. In each degree use monomials in the positive generators
and the indicated module generators, then close their images
under the degree-zero generators acting on the finite test.
The resulting increasing span stabilizes. Each fixed operation
uses only finitely many regular types. This permits calculation
of successive dimension differences without a global finite
presentation of \(\cA\). If a word is an idempotent only on the
tested spaces, one takes its induced image on the graded spaces
there. There is no need to extend its idempotence to the
untested fibres.

\subsection{Simultaneous labels}
Concatenate the tuples of Section~\ref{sec:list}. The invariant
evaluations at this one enlarged tuple surject onto the full
excursion image on the unit by reindexing. For each of the
finitely many proposed parameters include arguments spanning the
image algebra on the faithful representation. The argument in
Proposition~\ref{prop:rank} shows that the resulting tuple has
closed orbit and stabilizer \(Z_D(\sigma)\), also after adding
more arguments. Thus Theorem~\ref{thm:depth} gives a stabilizer
calculation including nonelliptic parameters.

For clarity, we record the simultaneous consequence for systems
that have the semisimple parameter description of characters on
the additional tests too. Here the excursion action on a moving
space is the one with those legs left open, from the invariant
part of \eqref{eq:regular}.

We construct a common filtered module for all the tests.
The filtration uses a fixed exhaustion of the simple \(D\)-types;
the module carrying the operations is independent of it. On
passing to successive quotients the separate arguments evaluate
at the parameter, while their extensions remain on the filtered
module.

\begin{theorem}[Simultaneous orbit filtration]\label{cor:alltests}
Assume the character description on all the finite moving
tests. Let \(A\) be a split finite-dimensional semisimple algebra
acting compatibly on the regular coefficient and the tests.
For a fixed semisimple \(\sigma\), put \(S=Z_D(\sigma)\).
There is a common \(D\)-equivariant module \(\cA_\sigma\)
with commuting \(A\)-action and the universal argument matrices
of \eqref{eq:regular}, such that
\[
  H_{J,W,\sigma}=(\cA_\sigma\otimes W|_{\rm diag})^D
\]
with its actual operators. For any increasing finite exhaustion
of the simple \(D\)-types there is a functorial filtration in
two steps, finite on each test, with locally finite rational
\(S\)-modules \(L_{n,j}\) satisfying
\[
   \gr_j\gr_n H_{J,W,\sigma}\simeq
                  (L_{n,j}\otimes W_{\sigma^J})^S
\]
as \(A\)- and \(\Pi^J\)-modules. In particular with
\(L_\sigma=\bigoplus_{n,j}L_{n,j}\) one has finite
\(S\)-multiplicities and
\[
       (H_{J,W,\sigma})^{\ssm}
       \simeq (L_\sigma\otimes W_{\sigma^J})^S .
\]
\end{theorem}

\begin{proof}
\emph{One orbit for all arguments.}
Let \(\mathscr R\) be the filtered union of coordinate rings of
finite tuples of \(D\), with one coordinate for each argument
in \(\Pi\). It acts on \(\cA\) by \eqref{eq:regular}. Let
\(I\) be the kernel of restriction to the conjugates of
\(\sigma\) in all coordinates and put
\(\fm=I\cap\mathscr R^D\).
Already on a spanning tuple the orbit is closed with stabilizer
\(S\). Its coordinate functions therefore give
\(\mathscr R/I=k[D/S]\). Form \(\cA_\sigma\) as the union
of the subspaces killed by powers of \(\fm\).
The invariant action commutes with every matrix entry, and
each \(D\)-isotypic component is finite dimensional. Taking
finite tests therefore gives exactly the simultaneous primary
spaces claimed, including their separate argument actions.

\emph{Finite generation on each stage.}
Let \(E_n\) be the sum of the entire isotypic components
in \(\cA_\sigma\) specified by the first \(n\) stages of the
exhaustion. Set
\[
 M_n=\mathscr R E_n,\qquad M_0=0,\qquad
                  B_n'=M_n/M_{n-1}.
\]
Each \(M_n\) is killed by some power of \(\fm\), since \(E_n\)
is finite dimensional. The image \(R_n\) of \(\mathscr R\)
on \(M_n\) is a finite-type algebra. Indeed restriction to
\(E_n\) injects \(R_n\) into \(\Hom(E_n,\cA)\), by commutativity.
The entries of a faithful representation and its dual generate
each coordinate ring. As the argument varies, the span of
these entries under conjugation involves only the finitely
many simple types of the corresponding endomorphism spaces.
Each has finite multiplicity in \(\Hom(E_n,\cA)\) by tensor
adjunction and finite multiplicities in \(\cA\). Thus the
generating entries span a finite-dimensional space in \(R_n\).
In particular a finite tuple generates \(R_n\), and we can
include a spanning tuple for \(\sigma\).

When \(M_n\ne0\), the kernel of \(\mathscr R\to R_n\) is
contained in \(I\). Otherwise its restriction to \(D/S\)
is a nonzero stable ideal, hence the unit ideal by transitivity.
Exactness of invariants then lifts one to an invariant in the
kernel. But such an invariant acts as one plus a nilpotent
on \(M_n\), a contradiction. Thus the closed orbit in this
finite-type presentation is the very same \(D/S\), and the
finite tuple orbit ideal maps onto the image of \(I\).
Indeed the quotient of the finite tuple ring by its orbit
ideal maps isomorphically to \(k[D/S]\).

\emph{Layers and operators.}
Take the increasing filtration by \(M_n\), then the decreasing
\(I\)-adic filtration of \(B_n'\), and set
\[
    L_{n,j}= k_{\sigma}\otimes_{k[D/S]}
                   (I^jB_n'/I^{j+1}B_n').
\]
Here \(k_\sigma\) is the fibre at the chosen representative.
The first filtration exhausts each test in finitely many steps,
since its diagonal types occur in some \(E_n\) after dualizing.
For the second, apply the Rees estimate \eqref{eq:rees} to
the finite tuple just chosen, using the image of \(E_n\) as
generators of \(B_n'\). The invariant maximal ideal acts
nilpotently, so on every fixed test the descending filtration
ends in zero. This argument uses a different finite bound
for different tests and does not assert that \(I\) acts
nilpotently on the full module.

Exactness of \(D\)-invariants and descent along \(D\to D/S\)
give the formula for the layers. Every argument matrix
preserves both filtrations, and its entries modulo \(I\) are
their prescribed functions on the same orbit. Evaluation at
\(\sigma\) therefore identifies the actions for all arguments
at once. The layers are semisimple by reductivity of the
parameter closure, semisimplicity of \(A\) and commutation
with \(S\). Summing gives the asserted semisimplification.
For a simple \(S\)-type \(\tau\), lift its dual matrix
coefficients along \(k[D]\to k[S]\) and take a finite translation
span. This supplies a \(D\)-module whose restriction contains
\(\tau^\vee\). Its finite test bounds the total multiplicity
of \(\tau\) across all layers.
\end{proof}

The operations before taking the two associated gradeds live
on \(\cA_\sigma\). The construction supplies no splitting of
their extensions. In particular one cannot discard the
off-diagonal maps simply because the action on the unit has
no nilpotents.

\end{document}